\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[paperwidth=8.5in,paperheight=11in,textwidth=6.15in,textheight=8.96in,headheight=14pt,headsep=17pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,60,87}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true,
 pdftitle={The Aviles-Giga Gamma-limit on planar Lipschitz domains with free and clamped boundary conditions},
 pdfauthor={Qian Peng and Peiwei Wu}]{hyperref}
\usepackage{iftex}
\ifPDFTeX
 \input{glyphtounicode}
\fi
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{example}{Example}
\DeclareMathOperator{\dist}{dist}
\newcommand{\HH}{\mathcal H^1}
\newcommand{\R}{\mathbb R}
\newcommand{\bu}{\bar\Omega}
\newcommand{\rest}{\mathbin{\vrule height 1.2ex width .5pt\vrule height .5pt width .75ex}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\step}[2]{\par\smallskip\noindent\textbf{#1.\enspace #2.}\enspace}
\newcommand{\secs}[2]{Sections~\ref{#1}--\ref{#2}}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\e}[1]{\eqref{eq:#1}}

\allowdisplaybreaks[2]
\makeatletter
\let\originaladminfootnotes\@adminfootnotes
\renewcommand{\@adminfootnotes}{\begingroup\let\@date\@empty\originaladminfootnotes\endgroup}
\renewcommand{\@settitle}{\vspace*{-1.5em}\begin{center}\LARGE\bfseries\@title\end{center}}
\renewcommand{\@setauthors}{%
 \vspace{.6em}\begingroup\centering\normalsize\author@andify\authors\authors\par
 \smallskip\small\@date\par\medskip\endgroup}
\makeatother
\begin{document}

\title[The Aviles--Giga limit on planar Lipschitz domains]{The Aviles--Giga $\Gamma$-limit on planar Lipschitz domains\\[3pt] with free and clamped boundary conditions}
\author[Q. Peng]{Qian Peng}
\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
\author[P. Wu]{Peiwei Wu}
\date{December 26, 2026}
\begin{abstract}
On every bounded Lipschitz domain in the plane we determine the strong
$W^{1,1}$ $\Gamma$-limits of the Aviles--Giga functional with free boundary
and with the clamped data $u=0$, $\partial_\nu u=-1$.
The free limit is finite precisely when $|Du|=1$ almost everywhere and
the two Jin--Kohn entropy productions are finite measures. Its value is
$\frac13\int_{J_{Du}} |(Du)^+-(Du)^-|^3\,d\mathcal H^1$.
Every such $u$ admits approximation at this cost by potentials with
unit gradients in $BV(\Omega)$, without excess energy on the boundary.
Clamped competitors exist precisely when the outward normal $\nu$ belongs
to $H^{1/2}(\partial\Omega)$. In that case the limit requires zero trace
and adds to the free energy $8/3$ per unit length where the interior
gradient trace equals $\nu$.
The approximation rests on descent in potential height and a joint
count of sublevel components for $u$ and $-u$. Clipping to the distance and
smoothing in a shrinking collar recover both prescribed traces.
\end{abstract}
\maketitle
\vspace{-.7em}

\section{Free and clamped limits}\label{statement}

A fold of size $s$ costs order $s$ in gradient variation and only order $s^3$ in transition
energy. Infinitely many small folds may thus have finite energy and infinite variation.
To recover the energy one must approximate all these folds by gradients of a single potential.
The boundary adds a second difficulty. Even the distance to the sides of a square, a function
with just four folds, cannot be recovered with both its boundary data prescribed exactly.

Let $\Omega\subset\R^2$ be a bounded Lipschitz domain. We work componentwise if there are
several components. On $X=W^{1,1}(\Omega)$ with its strong topology put
\begin{equation}\label{eq:1}
 A_\epsilon(u)=\int_\Omega\left(\epsilon |D^2u|^2+
                   \frac{(1-|Du|^2)^2}{\epsilon}\right)\,dx,
        \qquad u\in W^{2,2}(\Omega).
\end{equation}
The norm is Frobenius. Set $A_\epsilon=+\infty$ elsewhere. Both traces are free.
Write $A_-,A_+$ for the $\Gamma$-lower and $\Gamma$-upper limits as $\epsilon\downarrow0$.
Let $J_p$ denote the approximate jump set of $p=Du$ with traces $p^\pm$. With
$j(s)=s^3/3$ define, for a unit gradient, its jump measure $\lambda$ and put
\begin{equation}\label{eq:2}
 \lambda=j(|p^+-p^-|)\,\HH\rest J_p,\qquad
 F(u)=
 \begin{cases}
 \lambda(\Omega)&p\in BV(\Omega;\mathbb S^1),\\
 +\infty&\text{otherwise}.
 \end{cases}
\end{equation}
Denote the lower semicontinuous envelope of $F$ on $X$ by $\bar F$ and the cubic jump
measure of a competitor $v$ on a Borel set $B$ by $J(v;B)$.

\topic{The two fluxes}
For a unit $n$, in the positively oriented frame $(n,n^\perp)$ for both argument and output, put
\[
 \Phi_n(z)=2\big(z_1-z_1^3/3-z_1z_2^2,\,
                      -z_2+z_2^3/3+z_2z_1^2\big).
\]
Return the output to physical coordinates. With $n_0=(1,0)$ and $n_1=2^{-1/2}(1,1)$ set
\begin{equation}\label{eq:3}
 \mu_u=\big(\operatorname{div}\Phi_{n_0}(p),
                  \operatorname{div}\Phi_{n_1}(p)\big),\qquad M_u=|\mu_u|.
\end{equation}
We use Euclidean variation and assign infinite mass if the distributions fail to define
a finite measure. In the notation of Ambrosio, De Lellis and Mantegazza
\cite[Definition~3.1 and Theorem~3.2]{ADLM}, the eikonal class is
\[
 \mathrm{AG}_e(\Omega)=
 \{u\in X: |Du|=1\ \text{a.e.},\ M_u(\Omega)<\infty\}.
\]
Our two fluxes carry a factor of two relative to their normalization.

\begin{theorem}[Free boundary and density]\label{main}
The strong $W^{1,1}$ $\Gamma$-limit of $A_\epsilon$ is $\bar F$.
It is finite exactly on $\mathrm{AG}_e(\Omega)$. For each $u$ in this class,
$M_u=\lambda$ as measures in $\Omega$ and
\begin{equation}\label{eq:4}
         A_-(u)=A_+(u)=\bar F(u)=\lambda(\Omega)=M_u(\Omega).
\end{equation}
There are potentials $v_i$ on neighborhoods of $\bu$ with locally BV unit gradients,
in particular $Dv_i\in BV(\Omega;\mathbb S^1)$, such that $v_i\to u$ uniformly on $\bu$
and strongly in $X$, and
\[
             J(v_i;\cdot)\rest\bu \ \rightharpoonup^*\ \lambda
                         \quad\text{on }\bu .
\]
The measures on the left include any walls of the extensions on $\partial\Omega$.
The limit is extended by zero there. The $v_i$ may be chosen semialgebraic.
\end{theorem}

The finite lower-energy hypothesis matters. We assume neither $Du\in BV_{\rm loc}$ nor
$\HH(J_p)<\infty$. Finiteness of the bare jump integral alone is not our criterion.
At a jump the mean errors from $p^\pm$ on the two half-balls tend to zero, with $p^+\ne p^-$
and $n_p$ pointing from the minus to the plus side.

\topic{Exact boundary data}
Write $\nu$ for the outward normal, $ds=d\HH$ on $\partial\Omega$, and $A_\epsilon^D$ for
\e{1} restricted to
\[
 \operatorname{Tr}v=0,\qquad (\operatorname{Tr}Dv)\cdot\nu=-1 ,
\]
with value $+\infty$ off this class. The traces are Sobolev traces for every $\epsilon>0$.
We impose no sign condition in the interior. Use $p_{\rm in}(x)$ for the strong
one-sided mean trace of $p$, characterized by
\[
 \lim_{r\downarrow0} r^{-2}\int_{\Omega\cap B_r(x)}
                          |p(y)-p_{\rm in}(x)|\,dy=0 .
\]

\begin{theorem}[Clamped boundary]\label{dirichlet}
The diffuse admissible class is nonempty if and only if
$\nu\in H^{1/2}(\partial\Omega;\R^2)$. The strong $W^{1,1}$ $\Gamma$-limit $\mathcal D$ exists. If the
condition fails, $\mathcal D$ and all $A_\epsilon^D$ are identically
$+\infty$. Otherwise
\[
 \mathcal D(u)=
 \begin{cases}
   \lambda(\Omega)+\dfrac83\HH(W_{\partial}),&\bar F(u)<\infty,\quad\operatorname{Tr}u=0,\\
   +\infty,&\text{otherwise},
 \end{cases}
 \qquad W_{\partial}=\{x\in\partial\Omega:p_{\rm in}(x)=\nu(x)\}.
\]
In the finite case $p_{\rm in}$ exists and belongs to $\{-\nu,\nu\}$ for length-a.e. boundary point.
\end{theorem}

Here $H^{1/2}$ is the fractional Sobolev space in boundary charts. Within the Lipschitz
class the condition is equivalent to local $H^{3/2}$ regularity of the graph functions.
It includes every bounded $C^2$ domain and excludes genuine corners.
On a disk, both signs of the distance have zero interior cost. The inward distance
has zero clamped cost, while its negative pays $8/3$ along the entire circumference.

\begin{theorem}[Compactness and selection]\label{selectionthm}
Put $P=\HH(\partial\Omega)$ and extend gradients by zero, denoted by a tilde.
For $E=A_\epsilon(v)<\infty$ and $h\in\R^2$,
\[
 \|\widetilde{Dv}(\cdot+h)-\widetilde{Dv}\|_{L^4(\R^2)}^4
 \le C_*\big(|h|(E+P)+\epsilon E\big)
\]
with a numerical constant. For either finite limit energy the estimate holds with that
energy and $\epsilon=0$. Bounded-energy families as $\epsilon\downarrow0$ are relatively
compact in $W^{1,s}$ for $1\le s<6$ after fixing the component means in the free case.
At $s=6$ compactness holds for almost minimizers but can fail at bounded energy.

The free limit vanishes exactly on eikonal potentials with all smooth entropy productions zero.
Equivalently, the gradient has unit length a.e. and in every interior ball it is a signed radial field about a point
of the ball or is continuous with straight characteristics extending across the ball.
For connected $\Omega$ the clamped minimum is zero precisely on disks, with the inward
distance as unique minimizer.

For free data, and for clamped data with $\nu\in H^{1/2}$, the minima converge.
The limits of sequences with vanishing excess over the minimum are precisely the limit
minimizers. For a sequence of admissible diffuse competitors converging in $X$ to such
a minimizer, vanishing excess is equivalent to weak convergence of the energy measures on $\bu$ to $\lambda$ in the free case
and to $\lambda+\tfrac83\HH\rest W_{\partial}$ in the clamped case.
In either case the bending and potential terms then converge separately
as measures to one half of the stated limit.
\end{theorem}

Both $\Gamma$-limits also hold in strong $W^{1,3}$ and, more generally,
in strong $W^{1,s}$ for each finite $s\ge1$ by \sref{compact}. The disk
estimates are in \sref{zero}, and a separation estimate for the minimizing
set on a fixed domain follows in \sref{minima}.

\topic{The two inequalities}
For any $\epsilon_i\downarrow0$ and $u_i\to u$ in $X$ with finite lower limit $L$ of the energies,
choose a subsequence attaining $L$ on which the energy measures converge weakly on $\bu$ to $m$.
We will prove
\begin{equation}\label{eq:5}
 \underbrace{\bar F(u)\le\lambda(\Omega)}_{\text{BV approximation}}
          \le M_u(\Omega)\le m(\Omega)\le m(\bu)=L .
\end{equation}
Conversely we need
\begin{equation}\label{eq:6}
                       A_+\le \bar F .
\end{equation}
For BV gradients this is the recovery problem of Conti--De Lellis \cite[Theorem~1]{CDL}
and Poliakovsky \cite[Corollary~1.1(i)]{P07} on $C^2$ domains. With our normalization the normal
profile $\epsilon s'=a^2-s^2$ costs $2\int_{-a}^a(a^2-s^2)\,ds=8a^3/3$.
We give a localized proof in \sref{kernels}. It works on compact sets and allows us to
change kernels before reaching a rough boundary.

\section{Background and strategy}\label{guide}

Aviles and Giga introduced the problem in the study of liquid crystals and investigated the defect
energy and its lower semicontinuity \cite{AG87,AG96,AG99}.
Jin and Kohn \cite{JK} used polynomial entropies to calibrate folds.
Ambrosio, De Lellis and Mantegazza \cite[Theorems~3.9 and~6.1]{ADLM} identified the line energy on
BV gradients and established the entropy lower bound.
Their normalization includes a factor $1/2$ in \e{1}, so the cubic coefficient there is $1/6$.
Conti and De Lellis \cite[Conjecture~1 and Theorem~1]{CDL} formulated the recovery
problem with the traces $(0,-1)$ and proved recovery on bounded $C^2$ domains
for BV unit gradients, preserving these traces when the limit has them.
See also \cite[Corollary~1.1(ii)]{P07}. With $p_{\rm in}=-\nu$,
Theorem~\ref{dirichlet} gives the recovery in \cite[Conjecture~1]{CDL}
on the finite entropy class, including gradients of infinite variation.
The distinction between the BV theorem and recovery for general bounded-energy
limits is explicit in Conti's report \cite[pp.~1894--1895]{C06} and in Ignat's
survey \cite[Section~6]{Ign}. In Theorem~\ref{dirichlet} the scalar trace is
preserved in the limit but the normal derivative can reverse sign. The cost
of this reversal is part of the limit functional.
Poliakovsky's estimate for interior convolutions \cite[Theorem~1.4]{P17} involves additional bounds
on increments of the gradient.

The pointwise structure theorem of De Lellis and Otto \cite{DLO} supplies the
length-almost-everywhere alternative used below.
The compactness theory includes the results of \cite{ADLM,DMKO}.
Ghiraldin and Lamy \cite{GL} related finite entropy production to critical Besov
regularity and the kinetic formulation. At zero production the kinetic rigidity theorem
is due to Jabin, Otto and Perthame \cite[Theorems~1.2--1.3]{JOP}.
Lorent and Peng studied rigidity for two vanishing entropies \cite{LP18} and factorization for
integrable productions \cite{LP23}.
Lamy and Marconi \cite{LM} obtained concentration for a class of entropies under supercritical Besov regularity.
Lamy, Lorent and Peng \cite[Theorems~1.2--1.3]{LLP} prove vortex rigidity for
tangential data on simply connected $C^2$ domains with square-integrable Jin--Kohn
productions on an enlarged domain. They also obtain local Besov estimates assuming
$W^{1,1}$ regularity in a collar and $L^p$ bounds on odd productions, $1<p\le2$.
Here the available productions are measures. Even vanishing mean oscillation will only be used with
a direction that may change with the scale.

\topic{Concentration and approximation}
Two recent manuscripts address concentration of entropy productions.
Kaiwen Jin \cite[Theorem~1]{Jin}, in a contribution merged into AIM on December 24, 2026, assumes locally
finite production for every $C^{1,1}$ entropy of a divergence-free unit field.
Tan, Wang and Wu \cite[Theorems~A and~B]{TWW}, submitted on December 24, 2026, assume local
finiteness for the two Jin--Kohn productions and also give directional increment limits.
For the field $p^\perp=(-p_2,p_1)$ their pair $(A,B)$ satisfies
\[
    (\Phi_{n_0}(p),\Phi_{n_1}(p))=-4\big(A(p^\perp),B(p^\perp)\big),
                       \qquad |p|=1 .
\]
Thus their density $|p^+-p^-|^3/12$ corresponds exactly to \e{2}.

These results cover the concentration consequence at the end of \sref{finish}.
In particular Lemma~\ref{pair} below is the estimate of \cite[Lemma~2.2]{TWW}
in gradient coordinates. We include a proof using a local translation inequality
that will also control the clipping error.
We use neither concentration theorem. Even with $M_u=\lambda$ in hand,
lower semicontinuity of the flux variation gives only
$\lambda(\Omega)\le\bar F(u)$. The reverse inequality requires a
single scalar potential whose gradient has unit length and finite
variation throughout the domain. The example in \sref{danger} shows
why filling small sets separately can lose a fixed amount at the joins.
The density assertion of Theorem~\ref{main} overcomes this difficulty.

\topic{Boundary data and zero states}
For the trace pair $(0,-1)$ the classical range characterization for second-order traces
on Lipschitz domains gives the admissibility criterion directly
\cite[Theorem~1.1]{Gey}. We include a lift with bounded gradient since it also enters
the recovery. A lift alone gives no small bound on the well energy in \e{1}.
The problem is to pass from the free approximation to this lift at the cost of exactly
the reversed part of the trace.

Ignat and Merlet \cite{IM} discuss the jump term across a prescribed exterior
extension for line energies. For smooth boundaries Marconi \cite[Section~1.3]{Mar}
incorporates boundary layers by continuing the potential as negative distance
outside and proves convergence of clamped minimizers to the distance on ellipses
\cite[Theorem~1.1]{Mar}. Here the normal may have only fractional regularity,
and even an admissible domain need not admit a smooth distance collar. The disk case of the zero-energy
classification goes back to
Jabin, Otto and Perthame \cite{JOP}. On the unit disk Lorent
\cite[Theorem~1.2]{Lor} estimated the gradient of a minimizer with zero scalar
trace up to a choice of sign. Lamy and Marconi \cite{LMV} proved quantitative
vortex stability for $C^{1,1}$ domains. Our disk estimates use the center of
the disk and the sign prescribed by the clamped data. On a general domain the selection assertion
characterizes limits of almost minimizers, leaving open uniqueness when the minimum is positive.

\topic{Five steps for the free problem}
\step{1}{Measure bounds}
We localize the Hessian determinant identity and identify the jump part by differentiation.
This gives $\lambda\le M_u\le m$ in $\Omega$. The measure $m$ may still have diffuse mass.

\step{2}{Descent by height}
For each sign $U=\pm u$ we follow paths on which the parameter is the drop of $U$.
Disjoint height intervals charge each ordinary step to convex jumps of $U$.
A common family of exceptional disks permits the construction from every required starting point. We
approximate the paths by finitely many segments carrying affine source values.

\step{3}{Turning for opposite data}
Two infima of distance cones approximate $u$ and $-u$ outside the disks.
For each infimum the turning of sublevels gives a signed wall integral.
A joint count of boundary components cancels the variation of the trace on a test circle.
The directed segments control components disjoint from the circle.

\step{4}{A local estimate}
We obtain a single sequence of exact eikonal potentials with a bound by $C\lambda$ on each fixed interior
compact set.
The constant can be large. Only the bound on a compact remainder of arbitrarily small jump mass will
enter the last step.

\step{5}{Sharp replacement}
We replace actual jumps in disjoint lenses, treat the free boundary by caps, and fill the remaining small disks.
These operations give the first inequality in \e{5}. Equality of the measures follows afterwards.

The local replacements used twice in this argument are developed in \secs{cones}{selection}.
The construction for Steps~2--4 occupies \secs{comparison}{limits}.
The boundary estimates, global approximation and local diffuse recovery occupy
\secs{boundary}{finish}.

\topic{From free to clamped data}
In \secs{admissible}{graph} we construct the lift, localize the lower bound across
the boundary and identify the trace on a graph. Write $d$ for the interior distance.
For a finite-energy $u$ of zero trace we have $u\le d$. Clipping a free approximant
to $d$ after a small upward shift produces the correct data near the boundary,
at the expense of a new interface. We estimate that interface by averaging the shift
in \secs{contact}{clip}. The final recovery uses a summable estimate for increments of
$Dd$ on dyadic strips in \secs{fractional}{recover}. It does not require
$Dd\in BV(\Omega)$. We prove Theorem~\ref{selectionthm} in \secs{compact}{minima}.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Measure & Meaning and domain\\
\midrule
$\lambda$ & cubic jump measure of the given $Du$ in $\Omega$\\
$M_u$ & Euclidean variation of the two flux divergences in $\Omega$\\
$m$ & diffuse energy limit on $\bu$, or $M_u$ in the interior construction\\
$J(v;\cdot)$ & cubic jump measure of a competitor $v$\\
$\Lambda_U^+$ & turning cost on convex jumps of $U=u$ or $-u$\\
\bottomrule
\end{tabular}
\end{center}

\section{The localized lower bound}\label{lower}

Fix the subsequence in \e{5}. Write $p_i=Du_i$, $H_i=D^2u_i$ and $e_i$ for the integrand of \e{1}.
Since $\|1-|p_i|^2\|_2^2=O(\epsilon_i)$, the gradients are bounded in $L^4$ and $|p|=1$ almost everywhere.
Interpolation with strong $L^1$ convergence gives strong $L^3$ convergence.
In particular the cubic fields converge in $L^1$.

\begin{lemma}\label{measures}
In $\Omega$ one has $M_u\le m$. For each smooth entropy $\Phi$ one also has
$|\operatorname{div}\Phi(p)|\le C_\Phi m$.
\end{lemma}
\begin{proof}
For a smooth potential with Hessian $H$ the divergence in the frame $(n,\tau)$ is
$2(1-|p|^2)(H_{nn}-H_{\tau\tau})$.
Rotation through $\theta$ combines the divergences in \e{3} with coefficients $\cos(2\theta)$ and $\sin(2\theta)$.
In particular
\begin{equation}\label{eq:7}
 \mu_{u_i}=2(1-|p_i|^2)\big((H_i)_{11}-(H_i)_{22},2(H_i)_{12}\big)\,dx.
\end{equation}
The identity $(H_{11}-H_{22})^2+4H_{12}^2=|H|^2-2\det H$ and Young's inequality imply
\begin{equation}\label{eq:8}
             |\mu_{u_i}|\le (e_i-2\epsilon_i\det H_i)\,dx .
\end{equation}
The determinant here is the Hessian null Lagrangian. With $v_j=\partial_jv$,
\begin{equation}\label{eq:9}
 \det D^2v=\partial_{12}(v_1v_2)
       -\tfrac12\partial_{11}(v_2^2)-\tfrac12\partial_{22}(v_1^2).
\end{equation}
Local smooth approximation gives these formulas in $W^{2,2}$.
For $0\le\psi\in C_c^\infty(\Omega)$ and a smooth vector test $\xi$ with $|\xi|\le\psi$ we obtain
\[
 |\langle\mu_{u_i},\xi\rangle|
 \le \int_\Omega \psi e_i\,dx+
       C\epsilon_i\|D^2\psi\|_\infty\|p_i\|_2^2 .
\]
The second term vanishes for each fixed test.
Pass to the limit and use duality for Euclidean variation.
Only interior tests have been used. In particular this proof allows $m(\partial\Omega)>0$.

Write $q(\theta)=(\cos\theta,\sin\theta)$.
In gradient coordinates a smooth entropy is a smooth map on the circle with
\begin{equation}\label{eq:10}
 \partial_\theta\Phi(q(\theta))=a(\theta)q(\theta).
\end{equation}
Near the circle extend by $\Phi(rq)=\Phi(q)-(r-1)a(\theta)q^\perp$ and cut off smoothly away from it.
On the circle the derivative sends $q$ to $-a q^\perp$ and $q^\perp$ to $a q$, so it is skew symmetric.
The symmetric part anywhere is bounded by $C_\Phi|1-|p|^2|$ at the argument $p$.
Contracting with $H_i$ gives $|\operatorname{div}\Phi(p_i)|\le C_\Phi |1-|p_i|^2||H_i|$.
Young's inequality and convergence of the fluxes now give the second assertion on the same subsequence.
\end{proof}

\topic{Two translation inequalities} For bounded compactly supported fields $F,G$ with finite divergence
measures, let $\Delta_h F=F(\cdot+h)-F$. Then
\begin{equation*}\tag{10a}\label{eq:x18}
 \left|\int\det(\Delta_h F,\Delta_h G)\right|
 \le 2|h|\left(\|G\|_\infty|\operatorname{div}F|+
                     \|F\|_\infty|\operatorname{div}G|\right),
\end{equation*}
with total masses on the right. For smooth fields decompose
\[
 \Delta_h F=h\int_0^1\operatorname{div}F(\cdot+th)\,dt+
       \nabla^\perp\int_0^1 h^\perp\cdot F(\cdot+th)\,dt.
\]
Integrate the second determinant by parts against $\operatorname{div}\Delta_h G$. Mollification proves
\e{x18} in general.

We also need a local version of \e{x18}. For fields $F,G$ with measure divergences and norms bounded by a fixed constant, a
cutoff $0\le\phi\le1$ supported inside, and a neighborhood $V$ containing all translated supports for
shifts in $[0,h]$ along the segment, the same proof gives
\begin{equation*}\tag{10b}\label{eq:x28}
 \left|\int\phi\det(\Delta_h F,\Delta_h G)\right|
 \le C|h|\left\{(|\operatorname{div}F|+|\operatorname{div}G|)(V)
                  +\int |D\phi|\,|\Delta_h G|\,dx\right\}.
\end{equation*}
The derivative on $\phi$ occurs only in the integration by parts of the rotated gradient. Local
mollification proves this also for Lipschitz cutoffs with a margin in $V$.

For unit states $p,q$ at chord distance $2a$ put $b=\sqrt{1-a^2}$ and write $\Delta\Phi_i=\Phi_{n_i}(p)-\Phi_{n_i}(q)$. We have
\[
 \det(\Delta\Phi_0,\Delta\Phi_1)
     =\frac{32}{3}a^4(1-2a^2/3)
     =\frac{32}{9}a^4(1+2b^2)\ge\frac29|p-q|^4 .
\]

Indeed rotate the states to $(b,\pm a)$. The output rotation and the double-angle
rotation of the pair, obtained by expanding the polynomials, both have determinant one. The differences there are $(0,-8a^3/3)$ and $(4a(1-2a^2/3),0)$.

\begin{lemma}[Two polynomial productions suffice]\label{pair}
If $p=Du$ has unit length a.e. and $M_u(\Omega)<\infty$, then every smooth
entropy in \e{10} satisfies $|\operatorname{div}\Phi(p)|\le C_\Phi M_u$.
\end{lemma}
\begin{proof}
We adapt the angular matching argument of Tan, Wang and Wu
\cite[Lemmas~2.1--2.2]{TWW} to the fluxes in \e{3}.
For $0\le\eta\le1$ smooth with compact support in an open $V\Subset\Omega$ put
\[
 Q_r(x)=\frac{1}{r|B_r|}\int_{B_r}|p(x+h)-p(x)|^4\,dh,
 \qquad x\in\operatorname{supp}\eta .
\]
Apply \e{x28} to $\boldsymbol\Phi=(\Phi_{n_0},\Phi_{n_1})$ evaluated at $p$,
with $\phi=\eta$. The translated supports lie in $V$ for $|h|\le r$ small.
The cutoff term in braces tends to zero uniformly for such shifts by
translation continuity in $L^1_{\rm loc}$. The chord bound, averaging in $h$
and division by $r$ give
\[
             \limsup_{r\downarrow0}\int\eta Q_r\,dx\le C M_u(V).
\]

The coefficient pair in \e{10} for $\boldsymbol\Phi$ is
$A(\theta)=(-2\sin 2\theta,2\cos 2\theta)$. For a fixed angle $t$ choose
\[
 b=-\frac{a'(t)}4(\cos 2t,\sin 2t)+\frac{a''(t)}8(\sin 2t,-\cos 2t),
 \qquad c=-a(t)-\frac{a''(t)}4 .
\]
Then $b\cdot A(\theta)-c$ agrees with $a(\theta)$ through order two at $t$.
Since $\partial_\theta q^\perp=-q$, integrating the Taylor remainder along
a shortest arc and matching the value by a constant vector $C_t$ give
\[
   |\Phi(w)-b\cdot\boldsymbol\Phi(w)-c w^\perp-C_t|
                      \le C_\Phi |w-q(t)|^4,\qquad |w|=1 .
\]
At a.e. $x$ choose $q(t)=p(x)$. Keep these coefficients fixed while testing
against the gradient of a nonnegative smooth mollifier $\rho_r(x-\cdot)$
of radius $r$. The constant drops out and $\operatorname{div}p^\perp=0$.
Since $\|D\rho_r\|_\infty\le Cr^{-3}$,
\[
 |(\operatorname{div}\Phi(p))*\rho_r(x)|
      \le C_\Phi\big((M_u*\rho_r)(x)+Q_r(x)\big).
\]
Given an open $U\Subset\Omega$ and $\psi\in C_c^\infty(U)$, take $\eta=1$
on its support with $\operatorname{supp}\eta\subset V\Subset U$.
Integration and passage to the limit give
$|\langle\operatorname{div}\Phi(p),\psi\rangle|
 \le C_\Phi\|\psi\|_\infty M_u(U)$.
Duality on open sets and exhaustion give the claim.
\end{proof}

\topic{The pointwise input}
The rotation $p\mapsto p^\perp$ converts our field into a divergence-free field.
If $F$ is a test entropy in Definition~1 of \cite{DLO}, then $\Phi(q)=F(q^\perp)$
satisfies \e{10}. Indeed apply the defining condition to the vortex
$x^\perp/|x|$ away from zero to get $q^\perp\cdot\partial_\theta\Phi(q)=0$.
Thus Lemma~\ref{measures} or~\ref{pair} gives Definition~2 of \cite{DLO}
and Theorem~1(a)--(c) there applies.
At $\HH$-almost every interior point there is either an approximate jump or
\begin{equation}\label{eq:11}
      \lim_{r\downarrow0}\frac{1}{|B_r|}\int_{B_r(x)}|p(y)-p_{x,r}|\,dy=0,
           \qquad p_{x,r}=\frac{1}{|B_r|}\int_{B_r(x)}p(y)\,dy .
\end{equation}
Equal traces in the structure theorem give the second alternative.
The jump set is countably rectifiable up to a length-null set.
Under \e{11} the means have norm tending to one.
At scale $r$ the based potential $[u(x+r\,\cdot)-u(x)]/r$ differs uniformly on the unit ball by
$o(1)$ from the linear function of slope $p_{x,r}/|p_{x,r}|$.
Indeed a violating subsequence has a further uniformly convergent subsequence by the Lipschitz
bound, and the $L^1$ convergence of the gradients identifies its limit.
This uses no convergence of the directions along the full family of scales.

\topic{A class independent of diffuse approximation}
Call $u$ admissible for the \emph{interior construction} if $|Du|=1$ a.e. and
there is a finite positive measure $m$ in $\Omega$ such that
$|\operatorname{div}\Phi(Du)|\le C_\Phi m$ for every smooth entropy.
This class equals $\mathrm{AG}_e(\Omega)$. Necessity follows by taking the two
polynomial fluxes, and Lemma~\ref{pair} gives sufficiency with $m=M_u$.
We can also take for $m$ the restriction of the original energy limit in \e{5}.
For these two choices $M_u\le m$ and the pointwise theorem just quoted applies.
An arbitrary controlling measure in the definition need only dominate $M_u$ up to a constant.
Every BV unit gradient belongs to this class by the chain rule below.

\section{Differentiation at the jumps}\label{jumps}

At a jump the same compactness argument gives locally uniform convergence to the two-plane potential.
Curl freeness passes to the blow-up, so the tangential components agree.
In normal and tangential coordinates the states are $(\pm a,b)$ in one order or the other, with $a>0$, $a^2+b^2=1$.
The blow-up is the maximum of its two planes at a convex jump and their minimum at a concave jump.
If $n_p$ has angle $\theta$, the vector of normal flux differences is
\begin{equation}\label{eq:12}
 \big((\Phi_{n_i}(p^+)-\Phi_{n_i}(p^-))\cdot n_p\big)_{i=0,1}
       =\pm j(2a)(\cos 2\theta,\sin 2\theta).
\end{equation}
In the normal frame this follows by direct substitution, with the positive sign for the maximum.
The double-angle rule gives the general formula, including the antipodal case.

\begin{lemma}\label{differentiation}
One has
\begin{equation}\label{eq:13}
                M_u\rest J_p=\lambda\le M_u .
\end{equation}
On any open set where a unit gradient $Dv$ is locally BV, $M_v=J(v;\cdot)$.
\end{lemma}
\begin{proof}
Decompose $J_p$ up to a null set into disjoint rectifiable pieces of finite length.
On each piece, with length measure $\sigma$, decompose $\mu_u=h\sigma+\mu^s$.
At $\sigma$-almost every $x$, length rescaled by $1/r$ tends to length on the tangent, and
\[
  \int_{B_{Cr}(x)}|h-h(x)|\,d\sigma+|\mu^s|(B_{Cr}(x))=o(r)
\]
for every fixed $C$ by differentiation.
The rescaled divergence has distributional limit given by the two half-ball states, by convergence
of their bounded fluxes in the mean.
This identifies $h(x)$ by \e{12}. A measure which is a divergence of a bounded field vanishes on length-null sets.
Indeed on a compact null set take cutoffs equal to one near the set and supported on shrinking ball
covers, with integrals of their gradients tending to zero by the sum of the radii.
Test the divergence against the product with an arbitrary smooth function and use regularity of the measure.
This proves \e{13} and the same restriction rule for any fixed entropy production.

For a BV unit gradient the diffuse derivative is symmetric and annihilates its precise
representative $p$ by the chain rule applied to $|p|^2$.
Its polar is therefore proportional to $p^\perp\otimes p^\perp$.
By \e{10} the diffuse divergence vanishes.
The jump term is exactly \e{12}. We use the BV chain rule, slicing and trace theorems in the form of \cite{AFP}.
\end{proof}

\section{Why local fillings require a cost estimate}\label{danger}

The inequality still needed in \e{5} concerns global BV competitors.
A first idea is to fill each small disk by the largest Lipschitz extension of its boundary data.
Even an almost constant gradient can produce a wall of order one in this procedure.

\begin{example}
On $B_2$ put $u_a(x,t)=bt+a\,\dist(x,(a/2)\mathbb Z)$, where $0<a\le1/8$ and $b=\sqrt{1-a^2}$.
The states $(\pm a,b)$ alternate on strips of width $a/4$.
In a disk of radius $r\le1$ the cubic cost is at most
$(8r/a+1)\,2r\,j(2a)\le48a^2r$.
Yet the largest extension inside $B_1$ creates a joining cost of at least $9/8$.

Indeed on the upper arc $|x|<1/2$ the exterior state $p$ satisfies $p\cdot\nu\ge b\sqrt3/2-a/2>3/4$,
where $\nu$ is the outward normal.
At a point off the breakpoints a saturated chord from another point of the circle would have to end in
direction $p$.
Its length would be $2p\cdot\nu$, with horizontal displacement greater than $3a/2$.
It crosses an opposite-slope strip and cannot be saturated by $u_a$.
The trace alternatives in \sref{arcs} thus force the interior state to be $p-2(p\cdot\nu)\nu$.
The arc projects onto an interval of length one, giving the claim since $j(3/2)=9/8$.
\end{example}

We will use disks where the sum of their radii is controlled.
At a genuine jump we use a different shape for which both sides point into the patch.
The next sections establish the estimates needed for these two operations before constructing the
competitors to which they apply.

\section{Cone extensions and the sign of a wall}\label{cones}

All interior patches have closure in $\Omega$.
We use the continuous representative of each unit-gradient potential.
It is $1$-Lipschitz on convex subdomains, and on $\bu$ for its intrinsic length metric.
Indeed the intrinsic metric is locally bounded by a constant times Euclidean distance in
each Lipschitz graph chart, giving continuity up to the boundary and compactness on each
closed component. Subdivide any rectifiable path in the closure into portions lying in
interior balls or smaller charts. Translate each chart portion slightly in its own
inward vertical direction, use the interior length bound and pass to the limit at its
two endpoints. Summation gives the assertion.
For $1$-Lipschitz data $f$ on a compact set $S$ the largest such extension is
\begin{equation}\label{eq:14}
E(x)=\min_{y\in S}\{f(y)+|x-y|\}.
\end{equation}

It equals $f$ on $S$ and dominates every $1$-Lipschitz extension. At a differentiability point off
$S$, $DE$ is the unit direction from any minimizing source to the target.
The Lipschitz inequality is saturated along the entire segment, so an intermediate point with its
value under $E$ can replace the source.

The infimum is locally semiconcave away from $S$ by the upper Hessian bound for the distance cones.
Its gradient is locally BV. Its singular Hessian is negative semidefinite. At an infimum wall write
$p,q$ for the states in order along the normal $N=(p-q)/|p-q|$. This order follows from symmetry and
the sign of the singular Hessian. A flux $\Psi$ then contributes
\begin{equation}\label{eq:15}
-\operatorname{div}\Psi(D E)\big|_{\rm jump}
       =(\Psi(p)-\Psi(q))\cdot N\,\HH\rest J_{DE}.
\end{equation}

\topic{A flux on a proper arc} Fix a closed arc of length strictly below $2\pi$. There is a smooth
entropy with $\partial_\theta\Psi(q(\theta))=a(\theta)q(\theta)$ and $a(\theta)=\theta$ on the arc
in a chosen angle interval. Extend this scalar smoothly and periodically, then correct its two first
moments using two smooth bumps near nonparallel directions in the unused open arc. The vector
integral over a period is now zero. Integrating gives a periodic $\Psi$. For two directions in the
chosen arc at angles $m\pm\alpha$, $0\le\alpha<\pi$, the right-hand density in \e{15} is
\begin{equation}\label{eq:16}
\int_{-\alpha}^{\alpha}(m+s)\sin s\,ds
 =2(\sin\alpha-\alpha\cos\alpha)
 \ \ge\ \tfrac23\sin^3\alpha=|p-q|^3/12 .
\end{equation}

The difference has derivative $2\sin\alpha(\alpha-\sin\alpha\cos\alpha)\ge0$ and starts at zero. For
arbitrary states a smooth entropy has absolute \emph{normal} flux difference at most $C|p-q|^3$, by
integrating on the shorter arc and subtracting the constant value of $a$ at its midpoint.

There is no diffuse divergence of such an entropy for a locally BV unit gradient by the chain rule
in \sref{jumps}. We may subtract a constant vector from $\Psi$. If $e$ is a reference direction in
the arc, taking $a(e)=0$ and $\Psi(e)=0$ gives $|\Psi(p)|\le C|p-e|^2$ near $e$. We also use rotated
copies depending smoothly on position. The explicit spatial derivative then adds a bounded Lebesgue
density on a fixed annulus.

\section{Variation and traces up to a data arc}\label{arcs}

We call a smooth data arc \emph{regular} if the tangential derivative of the data is locally BV.
This will follow by slicing for the arcs that survive our finite constructions.
No uniform bound on their variation is required.
\begin{lemma}\label{edgelemma}
Suppose that near a source point the data lie on a single regular smooth embedded arc.
If on the side under consideration the patch lies in a disk of radius $R$ tangent at that point,
with such a disk for every nearby point of the arc, then $DE$ is locally BV up to the arc.
\end{lemma}
\begin{proof}
The hypothesis holds for circles and for the parabolic arcs used below.
For a strictly supporting arc of positive curvature the quotient
\[
        \frac{|x-y|^2}{2n_{\rm in}(y)\cdot(x-y)}
\]
is uniformly bounded for $y$ on compact subarcs and $x\ne y$ in the closed body, by quadratic
separation near the tangent and strict support away from it.

Work over a smaller arc. Split sources into a slightly larger compact subarc and the remaining
sources separated from the working neighborhood. Approximate the local trace in arclength by smooth
functions $f_k$ with $|f_k'|<1$, uniformly bounded $\int |f_k''|$ and uniform convergence, by
convolution on a larger interval and multiplication by factors tending to one. The local
approximation need not satisfy every chord constraint. Take the cone infimum with these source
values and the unchanged distant sources. It is $1$-Lipschitz and converges uniformly to the
original infimum. The endpoints of the approximated subarc are distant sources on the working
neighborhood.

At a smooth interior active source $y(s)$ of arclength $s$ the unit ray direction is
\begin{equation}\label{eq:17}
d=f_k'(s)y'(s)\ \pm\ b(s)n(s),\qquad b=\sqrt{1-(f_k')^2}.
\end{equation}

Both signs may be counted for an upper bound. In coordinates $X=y(s)+t d(s)$ the gradient is $d(s)$
on the active set. Its derivative norm times the absolute area Jacobian there is $|d'(s)|$ a.e.
Indeed, off the zero Jacobian set use a local inverse and $|\nabla s|=1/|\det(X_s,d)|$. On
measurable active subsets the approximate derivatives agree a.e. The critical image has area zero by
the area formula.

These arguments can be applied on countably many inverse charts. We have $|d'|\le |y''|+|f_k''|/b$.
Indeed the supporting disk gives $t^2\le 2Rt\,n_{\rm in}\cdot d\le 2Rtb$, hence $t\le2Rb$.
Integrating $|d^\prime|$ over this range of $t$ cancels the factor $1/b$. Thus the integral of the
positive part of the absolutely continuous Laplacian from such rays is uniformly bounded. At distant
active sources the upper touching cone bounds the positive Hessian eigenvalues by a fixed constant.

The singular Laplacian is nonpositive in the interior. On a smaller region reaching the arc, test
the Laplacian with cutoffs tending to one there and having bounded integral of the gradient, using a
strip of thickness $h$ with derivative $O(1/h)$ at the arc. Since the potentials are $1$-Lipschitz,
the negative mass is controlled by the positive mass plus this cutoff bound. The Hessian annihilates
the gradient a.e., and the singular Hessian has one sign, so this bounds its total variation too.
Passing to the uniform limit proves the local claim by distributional lower semicontinuity. This
argument is local on the given side and does not require an estimate at an arc endpoint.
\end{proof}

At regular arcs the interior gradient trace is unit and its tangential component is the trace
derivative. This follows by BV traces and tangential differentiation on parallel curves, or by
distributional integration by parts. At almost every trace point one can take limiting directions of
active rays. For an infimum, sources coalescing with a boundary point of a convex body have inward
or tangent limiting directions, by the tangent expansion at the source. Sources staying a positive
distance away give an actual saturated chord to the point. We use these alternatives also along
sequences, with the same tangent expansion on compact smooth subarcs.

\topic{Boundary integration with omissions} Suppose the arcs are regular except on a compact set of
length zero, possibly together with finitely many vertices. For a bounded flux whose divergence has
one sign inside, the flux formula with the a.e. traces still bounds the mass up to the boundary. To
see this, omit finitely many balls covering the exceptional set with sum of radii less than $\eta$.
Use cutoffs zero on the balls and one outside their doubles, taking the minimum of individual
cutoffs. The extra integral of the gradient is $O(\eta)$ and the omitted boundary length tends to
zero for the fixed piecewise smooth boundaries used here. Apply Gauss--Green away from the omissions
and Fatou to the nonnegative mass as $\eta\downarrow0$. Signed expressions below are used on compact
subsets or with a sign estimate after moving a controlled error to the other side. The same cutoff
argument works with a fixed smooth test factor.

\section{A disk estimate independent of trace variation}\label{disk}

\begin{lemma}\label{disklemma}
On a disk of radius $R$, the infimum in \e{14} from any $1$-Lipschitz boundary data satisfies
\begin{equation}\label{eq:18}
J(E;D_R)\le C R.
\end{equation}

The gradient is locally BV in the disk, and locally BV up to its regular arcs. If the old gradient
is BV near a surviving arc, the cost of joining there is at most $8/3$ times its length.
\end{lemma}
\begin{proof}
Scale to the unit disk and put $p=DE$. On $|x|\le 3/4$ a local BV bound follows from semiconcavity
and the cutoff argument in \sref{arcs}. In the outer region there are short and long rays. To
control the latter choose a smooth $0\le\chi\le1$, zero on $(-\infty,1/8]$ and one on
$[1/4,\infty)$. Use
\[
 G(x,p)=\chi(x\cdot p)\,p .
\]
At differentiability points a ray from the circle has length
\begin{equation}\label{eq:19}
t=x\cdot p+\sqrt{(x\cdot p)^2+1-|x|^2}.
\end{equation}

Where $\chi\ne0$ this length exceeds $1/4$, and the upper touching cone gives $\Delta_{\rm ac} E\le
4$ since only one Hessian eigenvalue can be nonzero. The diffuse divergence is $\chi\,\Delta_{\rm
diff}E+\chi'(x\cdot p)\,dx$ by $D_{\rm diff}p\,p=0$. Its positive part is bounded above by $C\,dx$.
Its jump part is
\begin{equation}\label{eq:20}
-\tfrac12\big(\chi(x\cdot p^+)+\chi(x\cdot p^-)\big)|p^+-p^-|\,\HH\rest J_p .
\end{equation}

Testing with interior cutoffs exhausting the disk of uniformly bounded $L^1$ gradient gives an
absolute bound for the integral of this last density in magnitude. This step uses only interior BV.

For $|x|\ge1/2$ rotate the entropy \e{16} to the arc $\{p:p\cdot x/|x|\le1/2\}$ centered at
$-x/|x|$. The explicit spatial derivatives are bounded. If a state is outside that arc it has
$\chi=1$. On those walls both the cubic cost and the absolute entropy flux are bounded by a constant
times the previously controlled weighted jump. On the remaining walls \e{16} controls the cubic cost
directly. Integrate with a fixed inner cutoff and the same outer exhaustion. The bounded flux, the
bounded spatial derivative and the weighted estimate give \e{18}.
\end{proof}

\section{Sharp replacement at a jump}\label{lens}

For $0<\kappa\le1/4$ use the normalized lens
\begin{equation}\label{eq:21}
L_\kappa=\{(x,t): |x|<1,\quad |t|<\kappa(1-x^2)\}.
\end{equation}

Normalize the jump at the origin by rigid motion and, if needed, negating the potential. The model is
\[
 u_0(x,t)= b x-a|t|,\qquad a>0,\quad a^2+b^2=1 .
\]

Choose $0<\kappa\le1/4$ with $2\kappa |b|<a/2$. On the lower and upper arcs of $L_\kappa$ the
respective gradients $p_-=(b,a)$ and $p_+=(b,-a)$ point strictly inward with a uniform margin. Let
$f_i\to u_0$ uniformly on the boundary and let the old exterior gradients converge on the two arcs
in $L^1$ to $p_-,p_+$, where the old unit gradients are locally BV near the open arcs, with regular
data $f_i$ and the same tangential derivative as the exterior traces. Assume $f_i$ are $1$-Lipschitz
in chord distance.

\begin{lemma}\label{lenslemma}
Let $E_i$ be the upper extension from the entire boundary. Delete balls of any fixed positive radii
about the two tips.
Then
\begin{equation}\label{eq:22}
 \limsup_i\big(\text{interior cubic cost and cost of joins outside the balls}\big)
       \le 2j(2a).
\end{equation}
For a convex jump one applies the construction to the negative potential and changes sign back.
\end{lemma}
\begin{proof}
The infimum from $u_0$ is exactly $u_0$. In either half, following the corresponding plane backwards
reaches the boundary in that half and gives equality. Thus $E_i\to u_0$ uniformly. At a compact
interior point, every limiting active ray has direction in $\{p_-,p_+\}$, and only the corresponding
one strictly inside either half. To see this, choose a plane active at the limiting source $y$. At
the target $z$,
\[
 u_0(z)\le u_0(y)+p_{\rm source}\cdot(z-y)
       \le u_0(y)+|z-y|=u_0(z).
\]
Thus the direction is exactly that plane's gradient and that plane is active at $z$. This argument
also holds for a boundary target and a noncoalescing source. On the outer arcs the tangential
components and the inward alternative for coalescing sources therefore give $L^1$ convergence of the
new traces by \sref{arcs}. Indeed, along any subsequence one can take a further subsequence with
convergence of the tangential traces almost everywhere. Strict inflow selects the correct normal
sign and boundedness gives $L^1$ convergence. The outer join cost tends to zero away from the tips.

On compact interior subsets $D E_i$ have uniformly bounded variation by semiconcavity and converge
in $L^1$ to $D u_0$. With $n$ vertical, $-\operatorname{div}\Phi_n(D E_i)$ converges
distributionally to $j(2a)\HH\rest\{t=0\}$. The positive cubic wall measures have the same limit
there. Indeed the traces at every approximate jump under consideration are within $o_i(1)$ of the
two-state set, uniformly on compact subsets by the preceding active-ray argument and passage to
traces. For two states near the same model state, both the absolute polynomial flux and the cubic
cost are $o_i(1)|p-q|$. Near different states the difference between the signed density in \e{15}
and the cubic density is $o_i(1)|p-q|$ by continuity, the exact two-state computation and $a>0$
fixed. Integrate against the uniform BV bound. This proves convergence against every compactly
supported continuous test.

It remains to exclude lost mass at the arcs. Near each compact subarc away from the tips choose a
small neighborhood and a proper arc of directions containing both the inward semicircles of the
nearby boundary and the corresponding constant gradient. Enlarge the direction arc slightly while
keeping it proper. All active directions sufficiently near that subarc belong to this enlarged arc
for large $i$. Otherwise take targets tending to the subarc with $i\to\infty$. A coalescing source
gives an inward limiting direction, and a separated source gives the constant gradient by the plane
argument. Choose a nonnegative smooth cutoff supported in that neighborhood, equal to one on a
smaller neighborhood, staying off the ridge. Apply \e{15}--\e{16} to the cutoff and subtract the
flux of the constant gradient. The interior term tends to zero by local gradient convergence and
boundedness, and the boundary term tends to zero by trace convergence. \sref{arcs} handles the
exceptional boundary set. A finite subcover of the surviving arcs leaves only a compact interior
region, where the limiting ridge has length at most two. This proves the lemma. In particular no
estimate uniform as $a\to0$ is required.
\end{proof}

\section{Selecting and joining patches}\label{selection}

We collect the choices used in the final approximation. A patch is an open lens or cap of scale $R$
in a ball $B_{cR}(z)$, with fixed $c$.
For any finite Borel measure $\rho$, suppose almost every center in the set to be covered admits
arbitrarily small patches $L$ with
\begin{equation}\label{eq:23}
          \rho(\partial L)=0,\qquad
          \rho(B_{5cR}(z))\le A_z\,\rho(L),\qquad A_z<\infty .
\end{equation}
Then a countable disjoint family covers the set up to $\rho$-measure zero.
Indeed group the centers according to integer bounds $A$ for $A_z$ and visit every bound infinitely often.
At a given stage omit the finitely many previously selected closed patches and take enclosing balls
small enough to miss those closures.
By the $5r$ covering lemma a disjoint collection of these balls has fivefold enlargements covering
the eligible centers.
By \e{23} their patches carry at least $1/A$ times the outer measure of the eligible centers.
Keep a finite subfamily with at least half this lower bound when it is positive.
A positive outer measure permanently missed in any group would force unbounded total mass.
The countably many null boundaries do not affect the conclusion.

\topic{Slices before the final choice of index}
Suppose $v_l$ are eikonal on neighborhoods of $\bu$, have locally BV gradients there, converge
uniformly on $\bu$ to $u$ and satisfy
\begin{equation}\label{eq:24}
            \sum_l\|Dv_l-Du\|_{L^1(\Omega)}<\infty .
\end{equation}
For a fixed center, frame and lens shape, coarea for dilations gives convergence of the sliced
gradients in $L^1$ on almost every boundary.
Indeed the dilation parameter is a smooth coordinate along each open arc, with nonvanishing transverse Jacobian.
For these radii, BV slicing and the trace theorem give, for every $l$,
both traces of $Dv_l$ equal to its slice almost everywhere. In particular the arclength
derivative of the scalar data $v_l$ is locally BV. It is the tangential component
of that slice.
One applies these facts on countably many compact charts.
The slice of $Du$ is just a restriction obtained by coarea. We need no BV trace of $Du$.
A finite measure charges at most countably many of the disjoint boundaries of the dilates.
All these choices are for one center at a time.

\topic{Tolerances}
For fixed $a>0$, $\kappa$, deleted tip radii and positive cost error, Lemma~\ref{lenslemma} gives a
positive tolerance on the sum of the normalized uniform error of the potential and the $L^1$ error
of the exterior gradients. Otherwise errors tending to zero and violating the conclusion would
contradict the lemma.
At a jump choose the dilation first with less than half the tolerance for $u$, then take $l$
sufficiently large for the finitely many chosen arcs.
This permits the tolerance to depend on the jump size.

\topic{Repairs}
After finitely many replacements keep a closed exceptional set $K$ containing the omitted tip
neighborhoods and vertices.
The new gradient is locally BV off $K$ by Lemma~\ref{edgelemma} and BV gluing.
Suppose $K$ is covered by finitely many open repair disks.
Before filling each disk $D$ increase its radius slightly so the current gradient has regular slices
on each compact subarc of $\partial D$ avoiding $K$.
Fill from the current values by \e{14} for an interior disk.
On the new good set the operation deletes the old interior cost and adds at most
$C\operatorname{rad}(D)$, including the join, by Lemma~\ref{disklemma}.
Set $K\leftarrow K\setminus D$. A still exceptional arc of $\partial D$ requires no regularity until
it survives the repairs.
The potentials agree on the gluing arcs and thus define a Sobolev potential with unit gradient.
Overlaps cost no extra term since every deleted cost is nonnegative.
This argument will also apply to disks meeting the free boundary, with the estimate of \sref{boundary}.

\section{The interior comparison}\label{comparison}

We turn to the main construction. The local estimate will be used only after fixing the patches of
\sref{selection}.
We work on one component of $\Omega$ at a time.
We assume only admissibility for the interior construction, with measure $m$ as in \sref{lower}.
Its role in the construction is to find scales at which the potential is approximately affine.
For $u\in\mathrm{AG}_e(\Omega)$ take $m=M_u$ and use Lemma~\ref{pair}.
If a diffuse sequence is given one may instead use its limiting measure
and Lemma~\ref{measures}. In either case $\lambda\le M_u\le m$ in $\Omega$.
No concentration property of $m$ is assumed.

For either sign $U=\pm u$ denote by $J_U^+$ and $J_U^-$ the convex and concave jumps of the potential,
respectively.
At either type of jump write
\begin{equation}\label{eq:25}
 a=|p^+-p^-|/2,\qquad b=\sqrt{1-a^2},\qquad
 \alpha=\arcsin a,\qquad k=2(a-b\alpha).
\end{equation}
We use $b\ge0$ by choosing the tangent orientation at each jump.
The density $k$ is the difference between the normal jump of the gradient and the turn of the
corresponding level, integrated in height.
It is the wall cost discussed in \cite[Section~1]{IM} under the notation $f_{\rm ARS}$.
On the full closed range,
\begin{equation}\label{eq:26}
          \tfrac14 j(2a)\le k\le\tfrac34 j(2a),\qquad
          \Lambda_U^+=k\,\HH\rest J_U^+ .
\end{equation}
The lower bound follows from \e{16}, and the upper one from
$2a^3-k=2b(\alpha-ab)\ge0$.
In particular $\Lambda_u^++\Lambda_{-u}^+\le 3\lambda/4$.

For a finite union of source segments the infimum of cones has only concave walls away from the sources.
The source values can be chosen to control the convex walls. The problem is to control the concave ones.
A single periodic entropy cannot give a positive uniform cubic lower bound for all of them.
Indeed the leading coefficient of the density in \e{15}, divided by the jump cubed, is
$a'(\theta)/12$ for the scalar coefficient in \e{10}, as follows by Taylor expansion on symmetric
small arcs.
This derivative cannot be strictly positive everywhere.
We will instead integrate the turning of sublevels and use both $u$ and $-u$ to control the circle terms.

\section{The cost in the height parameter}\label{height}

Suppose a straight step has length $l$ and lowers the assigned potential value, or \emph{price}, by $h\in(0,l]$.
A convex jump along it with that slope has cost $lk$ with $b=h/l$.
Parametrizing the step by this decrease gives the velocity cost
\begin{equation}\label{eq:27}
 \begin{aligned}
 \mathcal L(v)&=\max_{0\le\theta\le\pi/2}2\big(|v|\sin\theta-\theta\big)\\
 &=\begin{cases}
 0 & |v|\le1,\\
 2\big(\sqrt{|v|^2-1}-\arccos(1/|v|)\big)& |v|>1 .
 \end{cases}
 \end{aligned}
\end{equation}
It is convex, nonnegative and $2$-Lipschitz as a supremum of convex functions with this Lipschitz bound.
Writing $\mathcal L_0(s)=\mathcal L((s,0))$ gives
\begin{equation}\label{eq:28}
           h\mathcal L_0(l/h)=lk,\qquad
           \mathcal L_0(1/b)=k/b\quad (b>0).
\end{equation}
Only the convexity in velocity at fixed height parameter is used for lower semicontinuity.
There is no appeal to lower semicontinuity of a line energy with density $k$.

Consider for example $U(s,r)=bs+a|r|$ with $b>0$.
On the fold a decrease of $h$ requires length $h/b$ if one stays on the fold.
The resulting cost $hk/b$ is exactly the mass of $\Lambda_U^+$ on that height interval.
For $bs-a|r|$ one can instead follow either plane backwards at unit speed, with zero cost in \e{27}.
These choices account for ordinary steps. Near antipodal convex folds the speed $1/b$ becomes too large.
We will reserve disks in which a path may depart from the height rule.

\section{A single sequence for all interior compact sets}\label{rough}

\begin{proposition}\label{coarse}
For each $u\in\mathrm{AG}_e(\Omega)$ there exist semialgebraic potentials $v_l$ on open neighborhoods of $\bu$, with unit gradient locally BV
there, such that $v_l\to u$ uniformly on $\bu$ and strongly in $X$, and
\begin{equation}\label{eq:29}
       \limsup_{l\to\infty} J(v_l;P)\le C\lambda(P)
               \qquad \text{for every compact } P\Subset\Omega .
\end{equation}
The constant is independent of $P$.
\end{proposition}
The neighborhoods may shrink with $l$. No estimate of mass near the outer boundary is asserted in \e{29}.
The proof runs through \sref{limits}. We first control the scales on which ordinary steps can fail.
We then pass from paths to finite families of directed segments, compare the two signs on finitely
many test circles and repair the exceptional disks.
Finiteness at the circle comparison stage permits one choice of index for all its subfamilies.

\section{Compactness and rigidity at zero production}\label{rigidity}

In a blow-up at $x$ on scale $r$ the control measure becomes $m_{x,r}(B)=m(x+rB)/r$ on sets
contained in the rescaled open domain.
This scaling follows by testing a divergence after the change of variables.
\topic{Local compactness}
On a fixed ball, or locally inside a limiting half-plane, consider rescaled
unit gradients $p_i$ whose rescaled control measures $m_i$ tend to zero
on compact subsets. For concentric balls $B\Subset B'$ in the limiting open
set, apply \e{x28} with a cutoff equal to one on $B$ and supported in $B'$.
The chord determinant bound of \sref{lower} gives, for small $h$ and all large $i$,
\[
 \int_B |p_i(x+h)-p_i(x)|^4\,dx
       \le C|h|\big(m_i(B')+C_{B,B'}\big).
\]
Here the cutoff term needs only boundedness of the fluxes. Mollifying on
a smaller ball now gives a uniform $L^4$ approximation by a precompact
family at each fixed mollification radius. A diagonal subsequence converges
strongly in $L^4_{\rm loc}$. The limit is a unit gradient by local convergence
of the based potentials, and all smooth entropy productions vanish by the
bounds of \sref{comparison}.

\topic{Rigidity on a convex set} We give the argument for the case of the Jabin--Otto--Perthame
zero-energy theorem \cite{JOP} used here. Let $p$ denote the limiting unit gradient on an open
convex set $O$. For almost every $\xi\in S^1$,
\[
       \xi^\perp\cdot\nabla \mathbf{1}_{p\cdot\xi>0}=0 .
\]
Indeed the vector flux $\xi^\perp \mathbf{1}_{q\cdot\xi>0}$ on the state circle has two jumps. In
increasing angular order its derivative is the sum of the two atoms at $q=\pm\xi^\perp$, each with
vector weight $-q$. Replace the atoms by narrow identical smooth scalar bumps of integral one times
$-q(\theta)$. Their integrals cancel, giving the angular derivative of a periodic smooth entropy.
Choose its constant to match the step away from one transition. The primitives are uniformly bounded
and converge away from the two discontinuities. By Fubini the preimages of those discontinuities are
area-null for almost every $\xi$, which gives the equation.

For \emph{every} pair $x,y$ of Lebesgue points of $p$ in $O$ this implies
\begin{equation*}\tag{29a}\label{eq:29a}
\det(p(x),y-x)\det(p(y),y-x)\ge0 .
\end{equation*}
If the signs were strictly opposite, take a direction $\xi$ normal to $y-x$ and two small equal
balls at $x,y$. The averages of the indicators in the two balls differ by more than $1/2$, uniformly
for directions near $\xi$, by the strict signs and the Lebesgue point property. Choose a good nearby
direction $\xi'$ and move the second center to the projection of $y$ on $x+\mathbb R(\xi')^\perp$.
This changes its average arbitrarily little at the fixed radius. The averages must now be equal by
constancy along almost every parallel line in $O$. Convexity keeps all the connecting segments
inside $O$. This proves \e{29a} without a direction-dependent exceptional set of pairs.

If two distinct cluster values $p_1,p_2$ occur at $z\in O$ along Lebesgue points, the strict inequality
\[
                \det(p_1,d)\det(p_2,d)<0
\]
holds on two opposite open sectors of directions $d$. At every Lebesgue point $x=z+rd$ there,
\e{29a} applied along both sequences forces $p(x)$ to be parallel to $d$. The radial signs agree
throughout those sectors. Indeed for two radii $X=x-z$ and $Y=y-z$ the determinants of $X$ and $Y$
with $Y-X$ both equal $\det(X,Y)$. For noncollinear radii \e{29a} forces equal signs, and a third
radius compares collinear ones. Approaching $z$ from both sectors now gives cluster values $d,-d$
for every unit $d$ in the first sector, up to the common sign. For any remaining $x\ne z$, choose
such a $d$ nonparallel to $x-z$ and repeat the argument. Thus $p$ is a single signed radial field
a.e. throughout $O$.

In the remaining case the unique cluster values give a continuous representative by density of
Lebesgue points. The potential is $C^1$ and its gradient curves are straight. In fact along any
local integral curve the potential increases by arclength, so equality holds in the chord length
bound. Local existence and continuation give the whole chord of $O$ through each point. This also
applies on any ball avoiding the center in the radial case.

In a ball of radius $R$ with a continuous representative, lines through two points of the concentric
half-ball cannot meet inside with distinct directions. Intersecting the two lines therefore bounds
the sine of the angle by $2|x-y|/R$. For $|x-y|<R/4$ continuity along the segment selects the small
angle. For the other pairs use the diameter of the unit circle. This gives the Lipschitz constant
$8/R$ on the half-ball and the based affine error bound $4r/R$ on a concentric ball of radius $r\le
R/2$ by integration.

\section{Affine scales and the exceptional disks}\label{scales}

For closed interior balls put
\[
 f(x,r)=\min_{|e|=1}\ \max_{|y-x|\le r}
    |u(y)-u(x)-e\cdot(y-x)|/r .
\]
This is continuous in the center and positive radius. The two radii in the next estimate will allow
us to charge disjoint small balls and take steps in larger ones.

\begin{lemma}\label{scalelemma}
Fix $\delta=10^{-3}$ and $K=2^{21}$. There exists
$c_1>0$ such that, for both $A=K$ and $A=K/100$,
\begin{equation}\label{eq:30}
f(x,r)=\delta,\quad f(x,Ar)\le\delta
        \quad\Longrightarrow\quad m(B_{Ar}(x))\ge c_1 Ar .
\end{equation}
\end{lemma}
\begin{proof}
Otherwise normalize the larger radii to one and use the preceding compactness. Uniform convergence
of the based potentials holds up to the closed ball by the Lipschitz bound. A vortex in the
half-ball is impossible since the two opposite increments of a signed cone from its center by $1/4$
have the same sign and magnitude $1/4$, giving a second difference of magnitude $1/2$ against the
upper bound $4\delta$ from the affine comparison. A vortex outside the half-ball causes no
difficulty. The limiting field is thus continuous in the open half-ball. Applying the
affine estimate of \sref{rigidity} there gives a normalized error at radius $1/A$ of at most
$8/A\le 800/K<\delta/2$. This contradicts $f(x,r)=\delta$ after rescaling.
\end{proof}

\topic{The preliminary cover} Fix a compact inner target
$T=\{\operatorname{dist}(\cdot,\partial\Omega)\ge d\}\cap\Omega$ and work in a larger relatively
compact open set $G$ containing $T$. All auxiliary radii can be taken arbitrarily small relative to
the fixed distances to the outer boundary. Use a tolerance $\eta>0$. In an interior compact
neighborhood of $\bar G$ put into $E$ the length-null exceptions of the blow-up theorem and jump
differentiation, together with all jumps of half-size $a\ge a_0$, where $0<a_0<\delta/(100K^2)$ is
fixed. Include in the exceptions the failures of the jump strip estimate \e{32} for both signs. Its
proof uses only \sref{jumps}. These sets may be given measurable representatives containing the
indicated points. At every point outside $E$ the upper limit of $f$ is at most $2a_0$ by the affine
or jump blow-up. This also holds for $-u$.

Cover $E$ by countably many open disks of radii less than $\eta$. For the null set take total radius
at most $\eta$. For the large jumps use the $5r$ lemma on arbitrarily small balls $B_i$ with
$\lambda(B_i)\ge c_2\operatorname{rad}(B_i)$ by jump differentiation. The selected $B_i$ are
disjoint and the covering disks are $5B_i$. This gives, even after a further enlargement by at most
two, a charge by $C\lambda$ in the corresponding $O(\eta)$-neighborhood, plus $O(\eta)$ for all
null-set disks. Points failing the density assertion go in the null set.

Take a finite initial subfamily missing less than $\beta$ of $m|_E$, with $\beta$ as small as needed
below. Write $P_0$ for what remains of $\bar G$ after removing this finite union of open disks.
Choose $r_0$ small. The union of all larger balls $B_{Kr}$ in \e{30} for $A=K$ with center in $P_0$
and $Kr\le r_0$ has $m$-mass at most $2\beta$ for sufficiently small $r_0$. Indeed at a point $y$ of
such a ball, $f(y,2Kr)\ge\delta/(4K)$, by rebasing at $x$ an affine comparison on $B_{2Kr}(y)$ and
testing on $B_r(x)$. No point outside $E$ can belong to these unions for arbitrarily small $r_0$,
and the limiting intersection lies in $P_0$. This uses continuity from above of a finite measure,
with the balls taken open. Require all testing balls to be in the prescribed interior neighborhood.

Enlarge the finite subfamily to cover also the compact set in $P_0$ having no radius $0<R<r_0$ with
$f(x,R)<\delta/(2K)$. This set lies in $E$. Enlarge the radii of the finitely many chosen open disks
by a factor $5/4$ and denote the resulting disks by $D_i^0$. Set
\[
        P=T\setminus\bigcup_i D_i^0 .
\]
There is an open $W$ containing $P$ with $\bar W\Subset G$ disjoint from the closed disks at their
original radii and contained in the open good-radius set. Thus the union estimate $2\beta$ applies
also to centers in $\bar W$. The final repair allows one more generic enlargement of $D_i^0$.

\topic{Where descent may require an exceptional step}
Before choosing the step accuracy or the nets, fix $U=u$ or $U=-u$. We will use ordinary descent in
the following three cases.
\begin{enumerate}
\item a point satisfying \e{11},
\item a concave jump of $U$,
\item a convex jump of $U$ with $b\ge1/2$ satisfying \e{32}.
\end{enumerate}
Inside $W$ we cover every point that fails this test for at least one sign.
At every other point \sref{paths} will give ordinary steps for both signs at every accuracy.

Consider a point $x\in W$ failing the test for at least one sign. If there are arbitrarily small radii with $f\ge\delta$, take the largest
radius $r$ with $f(x,r)=\delta$ below a good $R$. It is below $R/K$ since $f(x,s)\le (R/s)f(x,R)$
for $s\le R$. Every radius in $(r,R]$ has error below $\delta$. In particular \e{30} applies both at
$Kr/100$ and at $Kr$. Apply the $5r$ covering lemma to \emph{the smaller balls} $B_{Kr/100}$. The
selected smaller balls are disjoint, and lie in the union of larger balls of $m$-mass at most
$2\beta$. Thus
\[
        \sum_{\rm selected} Kr\le 200\beta/c_1 .
\]
Their fivefold enlargements cover the indicated centers and lie in the respective $B_{Kr/20}$.

For each selected pair use a direction $e$ attaining $f(x,Kr)$ for $u$. A descending step from any
point of the closed fivefold enlargement goes to $x-(Kr/2)e$, or to $x+(Kr/2)e$ for $-u$. Its length
is at most $Kr$ and its drop is at least $(1/2-1/20-2\delta)Kr>Kr/3$. The entire segment lies in
$\overline B_{Kr/2}(x)$.

We call any such exceptional step a \emph{skip}. The remaining points needing skips have $f<\delta$
at every sufficiently small radius. They form a length-null set. Indeed ordinary steps are available
at all vanishing-oscillation points and at almost all jumps except possibly those with $b<1/2$,
whose model has affine error at least $a>\delta$ by taking opposite normal increments. Cover this
null set by balls of total radius arbitrarily small on which the same step construction works. More
explicitly split by a lower bound $1/j$ for the cutoff below which all radii work. Use centered
covers of arbitrarily small radii $s<1/(100j)$ and total radii below $\beta 2^{-j}$, with the good
plane taken at $20s$.

We have proved that all skipped segments can be chosen strictly inside a fixed countable collection
of open balls, with the sum of their radii at most $C\beta$. In each such ball the drop is at least
a fixed fraction of its radius and the length is at most a fixed multiple of the drop. These
statements apply for both signs. Choose $\beta$ small enough that even the enlarged total is below
$\eta$, and also small relative to the distance of $\bar G$ to the outer boundary. Merge
intersecting open balls into disjoint open disks $H_i$ with
\begin{equation}\label{eq:31}
\sum_i R_i\le\eta,\qquad R_i=\operatorname{rad}(H_i).
\end{equation}
For the countable version insert balls successively, merging intersecting pairs into an enclosing
ball of radius the sum. The descendants of a given ball are nested with converging radii and
centers, since each center displacement is bounded by the radius increase. The open limiting disks
either coincide or are disjoint, by the finite-stage construction. Their sum bound follows first for
finite subcollections. All are compactly inside $\Omega$. Write $H=\bigcup_i H_i$. For later use
write $B_j^*$ for the balls before merging, with radii $r_j^*$. A skipped segment assigned to $j$
lies in a fixed compact subset $C_j\Subset B_j^*$ and has height drop at least $c r_j^*$. One may
take for $C_j$ the concentric closed ball of half the radius. The merged disks will be used to join
paths.

\section{Descent by height and finite sets of sources}\label{paths}

Fix $W$ and the disks just selected. For $U=u$ or $U=-u$ we use the full measure $\Lambda_U^+$ of
\e{26}, including jumps of arbitrarily small $b$.
\begin{lemma}[Descent]\label{descent}
For each $z_0\in W\setminus H$ there is a Lipschitz path $\gamma:[0,T_0]\to\Omega$ from $z_0$ to a
point outside $W$. For the closed time set $F_\gamma=\gamma^{-1}(\Omega\setminus H)$,
\begin{equation*}\tag{31a}\label{eq:31a}
\begin{split}
 U(\gamma(t))&=U(z_0)-t\qquad(t\in F_\gamma),\\
 \gamma_\#\big(\mathbf{1}_{F_\gamma}\mathcal L(\dot\gamma)\,dt\big)
       &\le \Lambda_U^+ .
 \end{split}
\end{equation*}
In particular $\gamma$ is injective on $F_\gamma$. No condition on the height along excursions in $H$ is required.
\end{lemma}
\begin{proof}
At length-a.e. $z\in J_U^+$ with $b(z)\ge1/2$,
\begin{equation}\label{eq:32}
\lim_{h\downarrow0}
 \frac{\Lambda_U^+\big(B_{4h}(z)\cap\{U(z)-h<U<U(z)\}\big)}{h}
            =\frac{k(z)}{b(z)}=\mathcal L_0(1/b(z)).
\end{equation}
Indeed the rescaled measure tends to $k(z)$ times length on the tangent by rectifiable
differentiation as in \sref{jumps}. The based potentials converge uniformly on bounded sets to the
wedge with tangent slope $b$. In the rescaled ball the open strip cuts a tangent segment of length
$1/b\le2$, and its boundary and the sphere have zero limiting mass. Sandwich by strips expanded and
contracted by the uniform error and then let that error vanish. This proves \e{32}, including
$b=1/2$. The exceptions are therefore admissible in \sref{scales}.

For $0<\sigma<1/10$ concatenate straight steps with actual endpoint height drops $h>0$. Use the drop
as the duration of each step and interpolate linearly in space. An ordinary step from $z$ has
$l\le\sigma$, $h\ge l/3$, stays inside $W$, and satisfies
\begin{equation*}\tag{32a}\label{eq:32a}
h\mathcal L_0(l/h)
 \le \sigma h+
    \Lambda_U^+\big(B_{4h}(z)\cap\{U(z)-h<U<U(z)\}\big) .
\end{equation*}
At a point of vanishing mean oscillation take a backward step along the normalized average at the
chosen scale, using half the ball radius for $l$ and the affine approximation following \e{11}. At a
concave wedge follow either plane backwards. In both cases $h/l$ can be taken arbitrarily close to
one.

At a convex jump satisfying \e{32} follow the tangent in the descending direction. Then $h/l\to b$
as $l\to0$, so \e{32} and continuity of $\mathcal L_0$ give \e{32a} for the actual drop of all
sufficiently short steps. The remaining points admit skipped steps by \sref{scales}. The sets on
which a skip may be needed were fixed for every $\sigma$ simultaneously.

Both kinds of steps have speed bounded by a universal constant. Stop at an endpoint outside $W$,
allowing a last skip across its boundary. Order partial concatenations by extension, with step
intervals $[s,s+h)$ partitioning the elapsed time up to the final endpoint. At every endpoint the
prescribed height holds by addition and continuity, including at limits of endpoints.
Indeed a first failure could occur neither after a step nor at a limit of earlier
endpoints. The endpoint times are well ordered, since a step starts at each
nonterminal one and excludes other endpoints immediately to its right. All elapsed
times are bounded by $T_*=\operatorname{osc}_{\bar\Omega}U$.

A chain has an upper bound by union, adding the limiting endpoint by the common Lipschitz bound.
Indeed, every time strictly below the supremal duration already belongs to a step in some member,
and all later members preserve that step.
Images stay in a common compact subset of $\Omega$ by $\bar W\Subset\Omega$ and the size of the
balls. By Zorn's lemma a maximal concatenation exists. Its terminal point lies outside $W$, since otherwise another step is
available. Each concatenation uses at most countably many steps since the disjoint interiors of the
time intervals contain distinct rationals.

Extend the curves constantly to $[0,T_*]$. Push $\mathcal L(\dot\gamma_\sigma)\,dt$ forward along
the curves, with $\omega_\sigma$ the contribution of ordinary steps and $\zeta_\sigma$ that of
skips. The constant extension contributes zero. For continuous $\phi\ge0$ with compact support in
$\Omega$, extended by zero, \e{32a} gives
\begin{equation}\label{eq:33}
\int \phi\,d\omega_\sigma\le
 \sigma T_*\|\phi\|_\infty+
 \int\sup_{|y-x|\le 5\sigma}\phi(y)\,d\Lambda_U^+(x).
\end{equation}
The open height intervals of the steps are disjoint. Only the endpoint prices matter here, even if
$U$ reverses along the segment. Their charging sets in \e{32a} are therefore disjoint even when the
balls overlap. The distance from a point of a step to any charging point is at most
$l+4h\le5\sigma$.

\topic{The limit of the exceptional charges} The part of $\zeta_\sigma$ with original label $j$ is
supported in $C_j\Subset H$ and has mass at most $C r_j^*$. Both endpoint heights for that label lie
in an interval of length at most $2r_j^*$ by the Lipschitz bound on $B_j^*$. Disjointness bounds
their total duration by the same number, and the speeds are bounded. Every weak limit $\zeta$
therefore satisfies
\[
 \zeta\big(\Omega\setminus\textstyle\bigcup_{j\le N} C_j\big)
       \le C\sum_{j>N}r_j^*,\qquad \zeta(\Omega\setminus H)=0 .
\]
Use the open-set inequality for weak convergence and then summability. Support in the closure of $H$
alone would be insufficient if the disks were dense.

Pass to a subsequence with uniform path convergence, converging terminal times $T_\sigma\to T_0$ and
weak convergence of both measures. Denote the limit path by $\gamma$, restricted to $[0,T_0]$ when
speaking of its image. The terminal point is still outside $W$. If $\gamma(t)\notin H$ and $t<T_0$,
steps containing $t$ have duration tending to zero. Any subsequence of skips of duration bounded
below would use a fixed label on a further subsequence and put $\gamma(t)$ in $C_j$. Thus the height
identity passes to $t$ by the speed bound, with the terminal identity following directly.

The velocities on the extended interval converge weakly in $L^2$ to the limiting velocity by uniform
convergence and the uniform speed bound. The weights $\phi(\gamma_\sigma)$ converge uniformly.
Convexity of $\mathcal L$ gives weak lower semicontinuity of the integral with the fixed limiting
nonnegative weight, since it is convex and norm-continuous. Hence \e{33} implies
\[
      \gamma_\#\big(\mathcal L(\dot\gamma)\,dt\big)
                    \le \Lambda_U^+ +\zeta .
\]
Restricting to $\Omega\setminus H$ gives \e{31a}. This needs neither convergence of skipped time
intervals nor a formula for the velocity on a singular set.
\end{proof}

\begin{lemma}[Finite sources]\label{finite}
For each sign, as $n\to\infty$ with $W,H_i$ fixed, there exist finite families of directed segments
with affine prices, and possibly isolated priced points outside $W$, with the following properties.
\begin{enumerate}
\item The sources belong to $\Omega$ and include a net of $\bar\Omega\setminus H$ of mesh tending to
zero. Their prices differ uniformly from $U$ by $o_n(1)$. Absolute arclength slopes are at most one.
\item From every source in $W$ there is a finite continuous walk along the directed edges to the
exterior of $W$, with continuous prices along the walk. The sum of all upward price variations in
the indicated orientations is at most $C\eta+o_n(1)$.
\item For absolute price slope $c$ put
\begin{equation}\label{eq:34}
g(c)=2\big(\sqrt{1-c^2}-c\arccos c\big),\quad 0\le c\le1 .
\end{equation}
Let $G_n$ be the sum of $g(c)$ times length on the indexed edges, counting a bidirectional edge at
most twice. There exist $\delta_n\downarrow0$ and a single nonnegative measure $e_n$ of mass at most
$C\eta+o_n(1)$ such that for every Borel $A\subset\Omega$,
\begin{equation*}\tag{34a}\label{eq:34a}
G_n(A)\le \Lambda_U^+(A_{\delta_n})+ e_n(A).
\end{equation*}
Here $A_h=\{x\in\Omega:\operatorname{dist}(x,A)<h\}$, with the same convention below.
\end{enumerate}
\end{lemma}
\begin{proof}
Take a finite $1/n$-net of $\bu\setminus H$ in the intrinsic metric of $\bu$. Its centers may be
taken in $\Omega\setminus H$ since the disks stay away from the outer boundary. Use isolated points
for centers outside $W$ and a path of \e{31a} for each other center. Process the paths in order.
Stop a new path at the first meeting outside $H$ with a retained older path, retaining it to the end
if there is no such meeting. The test is closed on compact time sets. Mark each contact on both
paths, keeping all starting points. The prices $U$ agree at contacts and a continuation to the
exterior exists by induction. A path stopped at time zero uses the older contact. By injectivity on
$F_\gamma$ and the stopping rule the images of retained portions outside $H$ overlap only on a
finite set of endpoints. Their pushed costs in \e{31a} have no atoms there. Summing \e{31a} on the
respective images therefore gives a bound by $\Lambda_U^+$, with no factor for the number of paths.

\topic{Excursions through the disks} The preimage of $H$ in each retained interval is relatively
open. Each of its components maps into one disk. Over the finitely many paths remove finitely many
such excursions, leaving total arclength less than $1/n$ in the others. Include every terminal
excursion ending inside a disk. No marked point is removed. Add the boundary of each used disk just
once, traversable both ways, with prices $U$. Mark the finitely many ends of the removed excursions
on these circles. An excursion with both ends on the circle can be bypassed along it. For a terminal
excursion ending inside a disk and outside $W$, add one segment from its entry to its terminal
point, with price $U$ directed to the terminal point. A single such segment serves every terminal
visit to that disk. From any point of an added circle one can reach an exit used by a retained path
and then continue on that path, using the bypasses in its original time order. Thus routes to the
exterior still exist. Added lengths counting both orientations are $O(\eta)$ by \e{31}, regardless
of the number of visits. Figure~\ref{fig:holes} illustrates the construction.

Give all remaining curve pieces the price $U$. On $F_\gamma$ its derivative in time is $-1$ a.e. by
the height identity and differentiation on a measurable subset. Consequently $|\dot\gamma|\ge1$ a.e.
there and
\[
       |\dot\gamma|\, g(1/|\dot\gamma|)=\mathcal L(\dot\gamma).
\]
This is exactly the arclength charge of the retained portions outside $H$. It has the bound just
proved, and their upward variation is zero.

On the remaining short excursions and added pieces the charge is at most twice their length, and
their upward variation is at most their length.

\topic{Polygonal approximation} Subdivide the finitely many curves including all contacts,
attachments and net points. Interpolate position and price by chords in their parameters.
Sufficiently short chords are inside $\Omega$ and have absolute price slope at most one by local
$1$-Lipschitz continuity on the compact images. A chord of zero length has equal endpoint prices and
can be collapsed, identifying its nodes. Velocities and price derivatives of the interpolants
converge in $L^1$ to those of the curves by interval averaging, with uniform bounds for each finite
family. The charge integrand $|v|g(|s|/|v|)$ for velocity $v$ and price derivative $s$ is continuous
on $|s|\le|v|$, with value zero at zero velocity. The upward integrand is $s_+$. Make both
integrated absolute errors less than $1/n$ and the position and price errors less than $1/n$. Push
the exceptional charges and the positive parts of the interpolation errors forward by the polygonal
maps to obtain a single measure $e_n$ of mass at most $C\eta+o_n(1)$. The remaining charge seen on
$A$ came from $A_{2/n}$, giving \e{34a} with $\delta_n=2/n$. Directed walks survive subdivision and
interpolation with all designated nodes fixed. Incidental crossings and coincident portions with
different prices on different indexed edges are allowed.
\end{proof}

\section{Turning and interior components for finite sources}\label{turn}

Use polygonal enlargements $\Omega_n\supset\bu$ lying within distance $1/n$ of $\bu$.
Cover the closure by the interiors of finitely many small squares. Enlarge them
slightly and generically so that no unrelated sides are collinear and no vertex lies on
another side. Take the interior of the union of the closed squares, keeping different
components separated. Write $d_{\Omega_n}$ for the path metric on the
closed polygonal region $\overline{\Omega_n}$. These metrics restricted to each closed physical component
converge uniformly to $d_{\bu}$. They cannot exceed it. Any discrepancy along convergent pairs would give,
by compactness of paths of bounded speed, a shorter limiting curve in $\bu$.
Here we used continuity of intrinsic distance from \sref{cones}. Form
\[
       v_n(z)=\min_{(y,s)\text{ a priced source}}
                       (s+d_{\Omega_n}(y,z)),
\]
using all the priced sources for $u$. Use $w_n$ for the analogous infimum for $-u$. Thus \emph{both}
are upper extensions. The assigned prices need not all be attained when distinct segments compete.
Uniformly on $\bar\Omega$ we have $v_n\ge u-o(1)$, $w_n\ge -u-o(1)$, with uniform convergence to the
respective data on $\bar\Omega\setminus H$. Extract uniform limits $v,w$ on the whole closure, using
equicontinuity. The bounds use the intrinsic $1$-Lipschitz property of $u$ and the nets from
\sref{paths}.

\topic{Finite geometry} The polygon gives a finite decomposition before we apply the turning
formula. A shortest path in a polygon is straight except at vertices, and a shortest path can be
taken without repeating any vertex. This follows by local shortening along open sides and in the
interior. Thus the distance is the minimum of finitely many lengths with segment visibility
conditions, each condition semialgebraic. Minimizing over a priced segment gives a continuous
semialgebraic function by real quantifier elimination.
The possible formulas for the potential on an interior ball are particularly simple.
If the final leg meets a polygon vertex, take the last such vertex, including a grazing contact. The
value is a cone with the value of the potential at that vertex as price, by saturation.
Otherwise the entire straight arrival is visible under small perturbations of the source. A segment
endpoint or isolated point gives a cone.
An interior minimizing foot on an edge of price slope $s$ gives one of two planes, of tangential
slope $s$ and normal slope $\pm\sqrt{1-s^2}$, by differentiation along the edge.
When $|s|=1$, collinear arrivals lie on the same line and admit the corresponding plane formula there.
This gives a finite list of smooth formulas away from cone points.

The fields are eikonal a.e., with BV gradient locally, also on a neighborhood of $\bar\Omega$.
Indeed a finite semialgebraic partition on a compact ball has finitely many smooth interface arcs of
finite length (split into coordinate-monotone arcs), and cone Hessians $O(1/r)$ are integrable.
Lower-dimensional coincidences introduce no further variation, by deletion of point neighborhoods.

Write $K_D^\pm(V)$ for the integral of $k$ on the convex or concave walls of a finite potential $V$ in a disk $D$.
For either choice of sign and its own edges,
\[
                         K_D^+(V)\le G_n(D).
\]
Indeed, on balls disjoint from the sources the infimum is the upper extension from the sphere, by
taking the last crossing of a minimizing path. Local semiconcavity permits only concave walls there.
On an edge, if no local source is active, a strict gap to the local prices persists in a
neighborhood by continuity and finiteness, so those sources can be deleted.
At almost every remaining point of a convex wall the potential equals an active price and has the
same tangential derivative, by differentiation on the coincidence set.
The traces have this common tangential component $s$, and \e{25} gives precisely $k=g(|s|)$.
Counting coincident edges separately can only increase the upper bound.

We need no eikonal property for the uniform limits $v,w$ inside $H$. On $\Omega\setminus H$ we have
strong $L^2$ convergence of the gradients to $Du,-Du$. The uniform limits agree with those functions
there, their derivatives agree a.e. on the coincidence set by locality, and weak $L^2$ convergence
and the unit norms give strong convergence on that measurable set.

\topic{Integrated turning}
For the next identity the index $n$ is fixed. It is important that only finitely many exceptional
levels need be deleted for this geometry.

Let $D\Subset W$ be a disk of radius $r_D$, with outer normal $n_D$ and unit tangent $\tau$. Use
generic radii so all sliced arcs are regular and the traces of the gradients of the countable
sequence are unambiguous at length-a.e. point. Let $V$ denote one finite potential. Choose $L<M$
with the range in $(L,M)$, using $L$ here only for the lower integration endpoint. Write
$\chi_D(V,t)$ for the ordinary Euler characteristic of $\{V<t\}$ in the closed disk at a regular
value, equivalently of its closure.

\begin{lemma}[Turning identity]\label{turning}
With the preceding notation,
\begin{equation}\label{eq:35}
\begin{split}
 K_D^-(V)-K_D^+(V)
 ={}& 2\pi\int_L^M\chi_D(V,t)\,dt
     -\int_{\partial D}\frac{M-V}{r_D}\,ds\\
 &-\int_{\partial D}
  \left[n_D\cdot DV+
    \arccos(n_D\cdot DV)|\partial_\tau V|\right]\,ds .
\end{split}
\end{equation}
\end{lemma}
\begin{proof}
For a.e. $t$ the level is a finite collection of piecewise smooth arcs and circles, crosses smooth
interfaces transversally and misses all vertices. This follows by splitting the finite semialgebraic
arcs into monotone pieces and excluding constant values, critical values and endpoints. At these
values a local collar at each smooth edge and transverse corner gives the same homotopy type for the
strict relative sublevel and its closure. Apply planar Gauss--Bonnet with outward normals. On smooth
level arcs the curvature is $\operatorname{div}DV$. Integrating in $t$ gives its absolutely
continuous integral by coarea. At a wall the exterior turn of the sublevel set is $+2\alpha$ at a
convex wedge and $-2\alpha$ at a concave one. For instance in tangent and normal coordinates the
first-order potential is $bs\pm a|q|$ with $b>0$, and the sublevel normal rotates through the signed
shorter angle. Integration in height multiplies by $b$. A wall with $b=0$ contributes zero here. In
the distributional divergence of $DV$ the respective masses were $\pm2a$. The signs per unit length
are as follows.
\[
\begin{array}{lrrr}
\toprule
\text{wall} & \text{jump in }\Delta V &\text{integrated turn}&\text{turn minus jump}\\
\midrule
bs+a|q|&2a&2\alpha b&-k\\
bs-a|q|&-2a&-2\alpha b& k\\
\bottomrule
\end{array}
\]
Cone tips have integrable curvature and carry no point mass by the vanishing perimeter of shrinking circles.
Thus the integrated interior turning is $\int_{\partial D}n_D\cdot DV+K_D^--K_D^+$. The disk arcs
and their corners give the other two terms moved to the right in \e{35}, since a circular arc is
included for a height interval of length $M-V$ and each crossing has exterior angle
$\arccos(n_D\cdot DV)$, with coarea factor $|\partial_\tau V|$. This proves the identity, including
constant-height walls.
\end{proof}

\begin{example}[An unequal saddle] On the unit disk let $V=a|x|-b|y|$, $a=\sin\alpha$,
$b=\cos\alpha$, $0<\alpha<\pi/2$. There are two convex vertical rays and two concave horizontal
rays. For $-b<t<0$ the sublevel has two contractible components. For $t>0$ it is star-shaped about
the origin. Its integrated Euler characteristic is $M+2b$. In \e{35} the integral of $V$ on the
circle cancels the normal flux by homogeneity. In each quadrant the angle between the two normals
runs from $\pi/2-\alpha$ to $\pi-\alpha$. The result is
\[
 4\pi b-4\int_{\pi/2-\alpha}^{\pi-\alpha} s\sin s\,ds
 =4\big(b-(\pi/2-\alpha)a\big)-4(a-\alpha b).
\]
This is exactly the difference of the costs on the two pairs of rays. Ignoring a connected component
at negative heights changes the answer even when $a=b$.

\end{example}

\topic{Components disjoint from the circle} Write $B_D(V,t)$ for the number of components meeting
the boundary in a strict sublevel arc, and $I_D(V,t)$ for the number of interior components. At
regular levels $\chi_D\le B_D+I_D$ since holes reduce Euler characteristic. The directed walks imply
\begin{equation}\label{eq:36}
\int I_D(V,t)\,dt
           \le \sum_{\text{directed edges}}\int_{\text{edge}\cap D}
                          (\partial_s\mathrm{price})_+\,ds .
\end{equation}
In fact from any point of an interior component at height below $t$, follow a minimizing geodesic
backwards to a source. The whole geodesic lies below $t$ by the triangle inequality, so it cannot
touch $\partial D$. The source price is below $t$. Follow a directed walk from there. Up to its
first upward price crossing of $t$ it stays in the same component, since along an edge $V$ is at
most its price. Such a crossing must occur before exit, and each crossing on an indexed edge can
serve only one component, by looking immediately before it. Exclude the finitely many node prices
and the prices where any straight edge meets $\partial D$. Then the first upward crossing is in the
open disk. Integration by the one-dimensional area formula gives \e{36}, even when different edges
have the same image. In particular \e{36} charges the directed edges only once. There is no
multiplicity from the number of paths.

\section{Boundary components for the two signs}\label{classes}

The terms from the circular boundary in \e{35} have order $r_D$, too large to sum over a covering at
a fine scale. We count boundary components of opposite sign together before integrating in height.
Use $L=-M$ with $M$ sufficiently large and fixed for this construction.

On the circle write $F=u|_{\partial D}$. Define $T_D(u,t)$ as the number of equivalence classes of
boundary points with $u<t$, where equivalence means connection by a path in $\bar D$ with $u<t$
throughout. Use the same definition for $-u$. Put $N_F(t)=\#\{F=t\}$. Then for a.e. $t$
\begin{equation}\label{eq:37}
T_D(u,t)+T_D(-u,-t)\le 1+N_F(t)/2 .
\end{equation}

\topic{A planar count} Only continuity on $\bar D$ and a Lipschitz trace are needed for \e{37}.
Almost every level on the circle has finitely many preimages, each a genuine crossing, by the
one-dimensional area formula, differentiability a.e. and the null image of the zero derivative set.
Fix a countable dense set of boundary points. Exclude also the countably many minimax heights of
paths in the closed disk between pairs of those points for $u$ and, with the opposite sign, for
$-u$. At a remaining level take one marked point from this countable set in each strict boundary arc
of each sign. All counts used here are measurable. Every strict class meeting the boundary contains
a point of the dense set, and two such points are connected below $t$ precisely when their minimax
height is strictly below $t$. A lower bound on the class count can therefore be tested by countably
many finite tuples.

Approximate $u$ uniformly by piecewise linear functions on a triangulated topological disk with
exactly the same alternating boundary arcs up to moving the crossings, each containing its mark. To
construct these, identify the disk with a polygon by a homeomorphism, use fine boundary subdivisions
with no vertex at a crossing and at most one crossing per interval, interpolate vertex values, and
perturb interior vertex values slightly to avoid $t$. For a sufficiently fine triangulation the
marks retain their signs. The level consists of $N_F(t)/2$ disjoint arcs joining boundary points,
plus interior loops. Cutting along the arcs produces $1+N_F(t)/2$ pieces. Loops cannot split the
boundary contacts of a piece because the disk they enclose is interior and contains no
boundary-to-boundary arc. Consequently at most that many boundary classes occur for the two signs
together. A connection between marks for arbitrarily close approximations forces the corresponding
minimax height for the original function to be at most the threshold, hence strictly below it by the
exclusion. There are only finitely many pairs to check. This gives \e{37}, also when there is no
crossing.

\topic{The limiting circle estimate} Let $E_D=\partial D\setminus H$, and write $\ell_D=\mathcal
H^1(\partial D\cap H)$. On $E_D$ the limits $v,w$ equal $u,-u$. We claim
\begin{equation}\label{eq:38}
\begin{split}
 \limsup_n\int_{-M}^M [B_D(v_n,t)+B_D(w_n,-t)]\,dt
 \le {}&2M+\tfrac12\int_{\partial D}|\partial_\tau u|\,ds\\
       &+ \ell_D+\sum_i\mathcal H^1(\partial H_i\cap D) .
\end{split}
\end{equation}
We use circles for which the gradients converge in $L^1(E_D)$ for both signs. These can be chosen at
a.e. radius after passage to a subsequence by coarea and \sref{turn}. We use test disks with center
outside $H$. Thus $E_D\ne\varnothing$, since a connected circle covered by the disjoint open disks
would lie in one of them and so would its center.

\topic{Marked classes and holes} First consider finitely many marked points of $E_D$. At levels
different from their values, every strict connection of marks for $v$ persists for $v_n$ by uniform
convergence.

The number of classes for $v$ among marks below $t$ is bounded by
\begin{equation}\label{eq:39}
T_D(u,t)+\sum_i N_i(t),
\end{equation}
where $N_i$ counts level crossings of $u$ on $\partial H_i\cap\bar D$. Exclude endpoint values and
tangencies of the two circles, choosing test radii generically. Indeed $\partial H_i\cap\bar D$ is
an arc, a circle or empty. Its strict sublevel portions have at most $1+N_i(t)$ components when
nonempty. On this set $v=u$. If we formally join all these portions for each $i$, at most $N_i(t)$
classes are lost. These formal joins suffice for every $u$-connection of marks.

A strict connecting path has a positive margin. The difference $|v-u|$ in a disk of radius $R_i$ is
bounded by $4R_i$ by comparison with its boundary. Thus only finitely many large disks can cause
trouble for this path.

For each such disk bypass from first entrance to last exit by the formal join, in path order, or
equivalently collapse all its strict boundary portions to one node. To see finiteness even for paths
with repeated entrances, approximate the strict path by a polygonal one in the convex closed disk
with the same endpoints and margin reduced by at most half. It encounters each of the finitely many
disks in only finitely many intervals. This proves \e{39}.

The same argument works for $w$ with signs reversed. For the two signs \emph{together} a single
$\sum_i N_i$ suffices. In fact if $m_i^\pm$ count the strict portions of the two signs on that arc
or circle, the two losses are bounded by $(m_i^+-1)_++(m_i^--1)_+$. This is at most $N_i$ since
$m_i^++m_i^-\le N_i+1$ and the loss is zero for $N_i=0$.
For instance, four transverse crossings on a full circle give two strict arcs of each sign.
Joining the arcs of like sign loses at most two classes in total (Figure~\ref{fig:holes}).

\begin{figure}[tb]
\centering
\setlength{\unitlength}{1pt}
\newcommand{\holecircle}{%
 \qbezier(0,25)(12.5,25)(20,15)\qbezier(20,15)(25,8.33)(25,0)%
 \qbezier(25,0)(25,-8.33)(20,-15)\qbezier(20,-15)(12.5,-25)(0,-25)%
 \qbezier(0,-25)(-12.5,-25)(-20,-15)\qbezier(-20,-15)(-25,-8.33)(-25,0)%
 \qbezier(-25,0)(-25,8.33)(-20,15)\qbezier(-20,15)(-12.5,25)(0,25)}
\begin{picture}(372,95)
\small
\put(109,48){\holecircle}
\put(19,63){\vector(1,0){59}}\put(78,63){\line(1,0){11}}
\put(19,33){\vector(1,0){59}}\put(78,33){\line(1,0){11}}
\put(24,88){\vector(1,-1){25}}\put(49,63){\circle*{3}}
\put(53,73){\makebox(0,0)[l]{$c$}}
\put(19,63){\circle*{3}}\put(24,88){\circle*{3}}\put(19,33){\circle*{3}}
\put(11,63){\makebox(0,0){$z_1$}}\put(15,88){\makebox(0,0){$z_2$}}
\put(11,33){\makebox(0,0){$z_3$}}
\multiput(89,33)(0,30){2}{\circle*{3}\multiput(3,0)(3,0){12}{\circle*{0.9}}}
\multiput(129,33)(0,30){2}{\circle*{3}\vector(1,0){52}}
\put(109,48){\makebox(0,0){$H_i$}}
\put(96,6){\makebox(0,0){One circle for all visits}}
\put(284,48){\holecircle}
\multiput(259,48)(50,0){2}{\circle*{3}}
\multiput(284,23)(0,50){2}{\circle*{3}}
\put(261,71){\makebox(0,0)[r]{$u<t$}}\put(307,71){\makebox(0,0)[l]{$u>t$}}
\put(261,25){\makebox(0,0)[r]{$u>t$}}\put(307,25){\makebox(0,0)[l]{$u<t$}}
\put(284,48){\makebox(0,0){$H_i$}}
\put(284,6){\makebox(0,0){$N_i=4,\quad m_i^+=m_i^-=2$}}
\end{picture}
\caption{At its first contact $c$ the path from $z_2$ continues along the older
path. Both dotted excursions use the same circle for their bypasses.
On the right the dots mark crossings of a single level on a hole boundary.}
\label{fig:holes}
\end{figure}

The integral of $\sum_i N_i$ is bounded by the indicated sum of arc lengths by the area formula.
Values giving an endpoint on $\partial D$ form a countable exceptional set.

\topic{Unmarked arcs} Take nested finite subsets of $E_D$ with dense union, including endpoints of all
complementary intervals in their union. For a trace $G_n=v_n|_{\partial D}$ let $V_n^b=\int|G_n'|$.
Its limsup is at most $\int_{E_D}|F'|+\ell_D$. Given a nonempty finite set of marks, use their
cyclic partition, allowing one interval with coincident endpoints for a single mark.

The number of strict boundary arcs below $t$ not containing any mark is bounded, at regular values,
by \emph{half} the difference between the total crossing count and the number of successive pairs of
marks straddling $t$. In each partition interval an unmarked sublevel component uses two crossings,
beyond any crossing necessary for opposite endpoint signs. Integrating, the error is bounded by
\[
          \tfrac12\left(V_n^b-\sum_{\rm cyclic}|G_n(x_{j+1})-G_n(x_j)|\right).
\]
For fixed marks the sum converges to that for $F$.

As the marks increase, the limit is at least $\int_{E_D}|F'|$. Indeed interpolate $F$ linearly in
arclength across the complementary intervals. Its variation is the supremum over partitions on this
dense family, and its derivative equals $F'$ at a.e. point of $E_D$. The same reasoning applies to
the other sign. Thus the integrated error for the two signs together is at most $\ell_D$ in the
iterated upper limit. Each unmarked class requires an unmarked arc. For finitely many marks reverse
Fatou is valid for the class counts since they are bounded by the number of marks. We can now apply
\e{39}, \e{37} and the area formula, and then exhaust the marks. This proves \e{38}.

\topic{Cancellation} On adding \e{35} for $v_n,w_n$, the two disk curvature terms have sum tending
to $4\pi M$ up to an error $C\ell_D$. Indeed $v+w=0$ on $E_D$ and $|v+w|\le 4r_D$ on the circle by
its value at an exterior point. On $E_D$ the remaining boundary integrands sum in the limit to
$\pi|\partial_\tau u|$ since the two gradients are opposite and $\arccos s+\arccos(-s)=\pi$. Their
errors on the rest of the circle are bounded by $C\ell_D$. Let $Q_n$ denote the sum of the two
measures of upward price variation along directed edges. With \e{36}--\e{38} we get
\begin{equation}\label{eq:40}
\begin{aligned} \limsup_n \big[K_D^-(v_n)+K_D^-(w_n){}&
            -K_D^+(v_n)-K_D^+(w_n)-2\pi Q_n(D)\big]\\
 &\le (6+3\pi)\ell_D+2\pi\sum_i\mathcal H^1(\partial H_i\cap D). \end{aligned}
\end{equation}
Indeed \e{38} contributes $4\pi M+\pi\int_{\partial D}|\partial_\tau u|$ plus the two length errors
times $2\pi$. The curvature term cancels $4\pi M$ with error at most $4\ell_D$. The other boundary
integrands cancel the variation on $E_D$ and their sum is at least $-2$ on the missing arcs, where
$|\partial_\tau u|\le1$. This gives the displayed constants. Counting the two signs separately by
their boundary crossings would leave an error of order the radius on every disk.

\section{From disks to arbitrary compact subsets}\label{local}

Take a common length $s<\eta$ much smaller than $\operatorname{dist}(P,W^c)$ and a maximal
$s$-separated family of centers in $P_s\setminus H$. If $P$ is empty no tests are needed. Take test
disks about these finitely many centers with generic radii in $(3s,4s)$. Their closures are in $W$
and the disks enlarged by a factor two have bounded multiplicity by area comparison. The coarea
choices of \sref{classes} apply simultaneously. Every point of $P$ is covered except possibly in the
finitely many $H_i$ with $R_i\ge s/2$. A point in a smaller disk can first move to its boundary.
Each such boundary is outside the other open disks.

The total of the errors on the right of \e{40} over this family is $O(\eta)$. For the interior arcs
this follows from bounded multiplicity and \e{31}. For a hole with $R_i\le s$, at most a universal
number of test circles meet it, each in an arc of length $O(R_i)$ by the chord formula. For $R_i>s$,
any contributing center is outside $H_i$ and within $4s$ of its boundary. The separation bound in
this annulus gives at most $C R_i/s$ such centers, each contributing at most $8\pi s$. This proves
the assertion also for subfamilies.

Since $j\le4k$, \e{40}, the positive wall bounds and the directed variations in \sref{paths} give,
for every subfamily $\mathcal D$,
\begin{equation}\label{eq:41}
\limsup_n\sum_{D\in\mathcal D}J(v_n;D)
    \le C\lambda\left(\bigcup_{D\in\mathcal D}2D\right)+C\eta.
\end{equation}
To see the accounting, call the left side inside the limsup of \e{40} $Z_n(D)$. Before summation we have
\[
 J(v_n;D)\le 4\big(2G_n^u(D)+G_n^{-u}(D)+2\pi Q_n(D)+Z_n(D)\big)
\]
by solving for $K_D^-(v_n)$ and discarding $-K_D^-(w_n)$. Apply \e{34a} to the two graphs indexed by
$u,-u$. The $o_n(1)$-neighborhoods of the disks used to count the positive charges fit in $2D$. All
errors in \e{41} sum with bounded multiplicity or were already bounded in total. For the fixed
construction the family is finite, so we can choose a \emph{single} sufficiently large $n$ for all
its subfamilies, allowing one additional $\eta$. Take it large enough also for the uniform estimates
of \sref{turn} on and off $H$ to within $\eta$. In particular $\|v_n-u\|_{\infty,\bar\Omega}\le
C\eta$ by comparison with the boundaries of $H_i$.

Repair the finitely many preliminary disks and the finitely many $H_i$ with $R_i\ge s/2$ by the disk
construction of \secs{arcs}{disk}. Use slight generic enlargements, successively slicing the current
BV gradient, within the factors allowed in \sref{scales} and within factor two for $H_i$. Choose all
preliminary radii small enough that these enlarged disks lie inside $\Omega$. This is possible also
near $\partial G$, since $\bar G\Subset\Omega$ and the original covering can use arbitrarily small
radii. The resulting potential $\widehat v$ is still defined with locally BV gradient on a
neighborhood of $\bar\Omega$. Each disk deletes the old interior cost and adds at most $C$ times its
radius, including the outer join. In a compact $B\subset T$, the unreplaced cost is bounded by
\e{41} for disks meeting $B$. For repaired disks whose \emph{closures} meet $B$, thus counting the
joins, the charges from \sref{scales} use disjoint balls within $C\eta$ of $B$ or have small total
radius. Each doubled test disk used here lies in $B_{C\eta}$. Thus
\begin{equation}\label{eq:42}
J(\widehat v;B)\le C\lambda(B_{C\eta})+C\eta
\end{equation}
simultaneously for all such $B$, with constants independent of $B$ and $\eta$. The radii and the final
generic choices
need not depend on $B$.

Overlaps do not cause a convergence problem. The sum of the repair radii is bounded by
$C\lambda(\Omega)+C\eta$ and the largest is $O(\eta)$. The area of their union tends to zero.

Strong gradient convergence before repair as $\eta\to0$ follows from uniform convergence and the
unit norms, and is unchanged by the repairs. The change of potential has compact support in
$\Omega$, so Poincar\'e gives convergence in $L^1$. Uniform convergence follows from the common
intrinsic Lipschitz bound and compactness of $\bar\Omega$.

\section{Exhaustion and the order of the limits}\label{limits}

For each $d\downarrow0$ choose $G$ as in \sref{scales}. Send $\eta$ to zero along this exhaustion,
taking it smaller if necessary to keep all repairs interior. At each stage the two graphs use the
\emph{same} fixed collection of holes. Within a stage we fix the preliminary cover and transition
disks, construct the paths for increasingly fine nets, pass to the two uniform limits and choose the
finite test circles by slicing. We then take one member far enough along the sequence for \e{41} and
make the repairs. In particular the convergence on test circles is on the complement of the fixed
holes, and no uniform estimate on the complexity of the paths as the mesh decreases was used. For
any compact $B\Subset\Omega$, \e{42} applies eventually. Continuity from above of $\lambda$ gives
\e{29}. The repairs retain semialgebraicity. Every new source lies on a circle with
semialgebraic data and the Euclidean cone minimum is semialgebraic by projection.
One may restrict to a finite union of open boxes around $\bu$. No constraint is imposed
on the complexity of these finite descriptions. This proves Proposition~\ref{coarse}.\qed

Near a nonconvex boundary a general inward change of variables need not preserve the unit-gradient
constraint. We keep \e{29} as an interior estimate and construct new boundary patches.

\section{Boundary planes and turning at a polygonal graph}\label{boundary}

A Lipschitz graph may have infinite total curvature. We approximate the graph from outside, retain the
signs of the turns and
sum them against the values of the potential. We first identify the plane used for
the comparison.

\begin{lemma}[One-sided trace]\label{trace}
For every potential admissible for the interior construction the strong mean trace
$p_{\rm in}$ exists at length-a.e. boundary point. Its tangential component is the
arclength derivative of the boundary value. At these points the based potential
converges after dilation to the plane with this gradient on the limiting half-plane.
\end{lemma}
\begin{proof}
Fix a boundary chart. At length-a.e. point $x$ the graph is differentiable, its slope
has a Lebesgue value, the potential trace is differentiable in the chart, and
$m(B_r(x)\cap\Omega)=o(r)$. For the last assertion differentiate the interior measure,
extended by zero, with respect to length on the graph. They are mutually singular and
the graph length in the ball is $2r+o(r)$.

Take any sequence of radii tending to zero and use tangent coordinates $(X,T)$ with the
outer normal pointing up. The rescaled domains tend locally to the lower half-plane.
The Lipschitz bound in the original chart gives uniform equicontinuity of the based
potentials up to the moving boundary. Pass to a locally uniform limit $U$, for instance
by first extending with the common chart Lipschitz constant. Every chord in a compact
subset of the open half-plane is eventually interior, so $U$ is Euclidean $1$-Lipschitz up
to the line. By \sref{rigidity} the rescaled gradients converge strongly on interior
compact sets along a further subsequence and $DU$ has zero entropy productions.
Thin strips have arbitrarily small relative area, giving convergence in mean also up
to the boundary on bounded rescaled sets.

The trace is $U(X,0)=cX$, $|c|\le1$. If $|c|=1$, use
$|U(X,T)-cs|\le\sqrt{(X-s)^2+T^2}$ as $s\to\pm\infty$. This gives $U(X,T)=cX$.
If $|c|<1$ a signed radial potential has the wrong line trace. A horizontal characteristic
would have slope of absolute value one on an entire horizontal line, contrary to the
bound $|U(X,T)-cX|\le |T|$. Each remaining characteristic meets the boundary.
For an interior point of that characteristic the distance inequality just used is
an equality at the contact parameter $s$. Differentiating the touching bound in $s$
fixes the horizontal component of the gradient to be $c$. Continuity fixes the
vertical sign. Thus every such limit is a plane.

The normal sign is unique at every point under consideration. The set of cluster values of the averages
of the gradient over $B_r(x)\cap\Omega$ is connected by continuity in $r>0$. Every sequence tending to
zero has a subsequence with the plane property just proved, so at most two cluster values are possible.
There is only one. Since it has norm one, expanding the squared distance to this vector
gives convergence in mean. The preceding compactness argument now gives convergence
of the based potentials on the full sequence.
\end{proof}

\topic{The intrinsic extension} In one fixed chart take a local polygonal box $B$ below a polygonal graph
lying strictly above the physical graph. The box sides and bottom are far from the intended patch. Take
the graph close enough that the old semialgebraic eikonal field is defined on a neighborhood of the
closed box, shrinking the chart box if needed. Let $L$ be a disk or parabolic lens, $D=L\cap B$, and
$S_L=\partial L\cap\bar B$. Only transverse intersections are used, without vertices at crossings. On $D$
use
\begin{equation}\label{eq:x5}
 V(z)=\min_{y\in S_L}\{f(y)+d_{\bar B}(y,z)\},
\end{equation}
where $f$ is the old potential on $S_L$, possibly after negation. Negate back after filling. The
intrinsic distance in the closed box makes all prices compatible. The extension agrees on $S_L$, and can
be glued on a neighborhood of the physical closure. Indeed the part of $\partial B$ near the lens or disk
is strictly outside $\bu$. One may restrict the new neighborhood to avoid that artificial boundary. Each
component has data on its boundary in the uses below.

The minimum is semialgebraic, eikonal and locally semiconcave inside $D$ by the last straight segment
argument. For the unit constraint one may use a small interior ball free of sources. The last crossing by
a minimizing path represents the function inside as the infimum of unit distance cones from the sphere
with the values of the same extension. In particular its gradient has unit norm almost everywhere. The
gradient is BV up to the edges from within. To see the finiteness directly, bounded semialgebraic
components of the gradient have uniformly finitely many monotonicity intervals on almost every line
parallel to either coordinate axis, by finite cell decomposition, with a bound depending on this one
construction. Slice and integrate the one-dimensional variations. The smooth pieces have only finitely
many separating arcs of finite length. The derivative has no Cantor part, by smoothness off these arcs
and the BV structure theorem. All interior jumps of $V$ are concave by semiconcavity. Write $K^-(V;D)$
for their $k$-cost, $k=2(a-b\arccos b)$ as in \e{25}.

Orient every boundary with the region on its left. Let $d\Theta$ be signed curvature on smooth arcs plus
signed exterior turns in $(-\pi,\pi)$ at vertices. Write $n$ for the outer normal and set
\[
 H(n,p)=n\cdot p+\arccos(n\cdot p)\,|p\cdot\tau|.
\]
For $m_0<\min V\le\max V<M$ the turning identity is
\begin{equation}\label{eq:x6}
 K^-(V;D)=2\pi\int_{m_0}^M\chi(\{V<t\}\cap\bar D)\,dt
       -\int_{\partial D}(M-V)\,d\Theta
       -\int_{\partial D}H(n,DV)\,ds .
\end{equation}
Here $\chi$ is the ordinary Euler characteristic, equal at regular heights to
that of the closed sublevel by a collar deformation. All gradient traces
are taken from within $D$.

To extend \e{35}, we give the regularity details at the arcs. In a finite smooth semialgebraic
stratification, after splitting arcs at finitely many points, each incident two-dimensional piece has a
continuous limiting gradient on the open arc. Indeed the frontier of the graph of the bounded smooth
semialgebraic gradient has dimension at most one. Over a generic point of an arc its fiber is finite and
the cluster set from a connected local side is connected. Exclude the remaining finite set, including
endpoints. Tangential derivatives from both sides agree with the trace derivative. Omit their critical
values and constant values on all arcs. The levels then meet the arcs transversally, are smooth on open
pieces and have the one-sided normals just described. The integrated smooth-level curvature equals
$\int_D \Delta_{\rm ac} V$ by coarea, with absolute integrability by BV. A concave wall contributes
$-2b\arccos b$ in integrated turning and $-2a$ to the distributional Laplacian. Summing and using the
divergence formula gives the normal flux plus $K^-$. The angle at a regular level-boundary intersection
is $\arccos(n\cdot DV)$. The fixed vertices below the level contribute their signed turns, which
integrate with weight $M-V$. Applying planar turning componentwise including interior loops gives \e{x6}.
In particular arbitrarily many reflex vertices are allowed.

\topic{Two estimates for the right hand side} Every strict sublevel component in $\bar D$ reaches a
strict part of $S_L$. Follow a minimizing path back to its source until its first encounter with
$\partial L$. The path may run on the polygonal graph. It stays below the threshold, by the triangle
inequality in the closed box. Consequently the Euler characteristic is at most the number of strict data
intervals, counting intervals in the data set itself. For an oriented data arc with trace $f$ starting at
$z$, the integral of this count is
\begin{equation}\label{eq:x7}
                  M-f(z)+\int (-\partial_s f)_+\,ds.
\end{equation}
Count the initial interval when $f(z)<t$ and then the downcrossings. A circle may be cut at any point for
an upper bound.
On the free polygonal graph the trace satisfies $n\cdot DV\ge0$ almost everywhere. Near an interior point
of a side separated from the data, the box is locally a half-plane. A short final piece of a shortest
arrival to a nearby interior point can be chosen with a fixed positive length. It is straight by
convexity in that neighborhood. Let the target approach the side. The final direction has nonnegative
outward component. Hence for $w=\partial_\tau V$ the free integrand is
\begin{equation}\label{eq:x8}
 H_+(w)=\sqrt{1-w^2}+w\arcsin w,\qquad -1\le w\le1.
\end{equation}
It is convex, with derivative $\arcsin w$. This rules out losing the upper estimate by rapid oscillation
of the free trace.

\topic{Repairs at arbitrary graph points} Take a disk centered at a physical boundary point. Given a
small scale $r$, we can take a radius $R\in(r,2r)$ with at most $C_\Omega$ intersections with the graph,
all transverse at differentiability points that are Lebesgue points of the slope. Indeed the coarea
integral of the count on this interval is bounded by the graph length in the doubled disk, at most
$C_\Omega r$. The images of the exceptional and stationary sets have length zero. This allows other
full-measure slicing requirements too.

A transverse finite collection of intersections persists with the same count for a suitable polygonal
overgraph. We give the detail since uncontrolled polygonal corrugations could introduce artificial
components. At each root use a chart interval of radius $h$ on which the given graph differs from its
tangent by $o(h)$. Replace it on the central half interval by the tangent plus a strictly positive
vertical lift larger than this error and still $o(h)$. The crossing persists uniquely there by
transversality. On the outer two quarters the signed defining function of the smooth test arc is bounded
away from zero by $c h$. Connect there to a finely interpolated, slightly lifted overgraph, keeping the
same sign. For instance use the lifted tangent on the half interval and a linear cutoff blend to the
lifted original graph on the two quarters, then polygonally interpolate the blend with a further
arbitrarily small lift, leaving the central segment straight. Both functions being blended can be chosen
strictly above the original graph there. The approximation has a uniform Lipschitz bound. Elsewhere there
is positive separation for each fixed choice of the intervals. The overgraphs can converge uniformly and
in $W^{1,1}$ on the chart interval, since ordinary linear interpolation averages the derivative and the
modified intervals shrink. Their slopes at the crossings converge to the original slopes. The
construction works for any of the finitely crossed smooth arcs below.

After subtracting a constant, oscillations of the data and fill are $O_\Omega(R)$ by the local graph
metric. Use $M,m_0$ with range $O_\Omega(R)$. In \e{x7} there are boundedly many circular arcs with total
length at most $2\pi R$. The last term of \e{x6} is bounded by a constant times perimeter, $O_\Omega(R)$.
The circular curvature and the junction turns cost $O_\Omega(R)$. On each graph subarc the oriented
tangent angle has a lift in an interval of length at most $\pi$. For its successive values $\theta_j$,
summation by parts bounds
\begin{equation}\label{eq:x9}
 \left|\sum_j (M-V_j)(\theta_j-\theta_{j-1})\right|
 \le C\big(\sup |M-V|+\operatorname{Var}_{\rm arc} V\big)
 \le C_\Omega R .
\end{equation}
This uses bounded angles, with no bound on the sum of absolute turns. Thus $J(V;D)\le 4K^-(V;D)\le
C_\Omega R$. The circular join adds at most $16\pi R/3$. This bound on the whole artificial patch
includes any new wall over the physical boundary. The estimate also permits several components cut out by
a disk.

\section{Boundary caps of vanishing cost}\label{caps}

Fix a good boundary point of Lemma~\ref{trace}. Use the tangent frame $(X,T)$ centered there, with
outward normal in the positive $T$ direction. Write $e=p_{\rm in}$ there, changing the signs of $u$, its
approximants and $e$ if necessary so that $e_T\ge0$. When $e_T>0$ fix $0<\kappa\le1/4$ with
$2\kappa|e_X|<e_T/2$. When $e_T=0$ use a small fixed $\kappa>0$ and send it to zero at the end. For
$R\in[r,2r]$ use a full lens with lower and upper arcs
\[
 T=\sigma R\mp \kappa(R-X^2/R),\qquad -R\le X\le R.
\]
Here $\sigma=\sigma(r)>0$ tends to zero but dominates the rescaled deviation of the physical boundary
from the tangent line on the working chart portion. Use a bound at least twice that deviation divided by
$r$, increasing it by $o(1)>0$. Both tips and the upper arc are exterior. Distances in this paragraph and
the ensuing limiting comparisons are normalized by $R$ when stated in the limiting lens.

\topic{Selecting two crossings} The chart need not be a graph in tangent coordinates. Parametrize it in
the original horizontal variable $s$, with $s=0$ at the center and positive tangent orientation of $X$.
On $|s|\le C r$ one has
\[
 X(s)=c s+o(r),\quad T(s)=o(r),\quad
 \int_{-Cr}^{Cr}\big(|X'-c|+|T'|\big)ds=o(r),\qquad c>0 .
\]
All possible intersections lie on this portion for a sufficiently large fixed $C$. The lower-arc equation
forces $|X|/R=1+o(1)$, so on each side roots lie in a fixed band $|s|\asymp r$. In those bands solve
\[
        T(s)=(\sigma-\kappa)\rho(s)+\kappa X(s)^2/\rho(s)
\]
for the positive radius $\rho$. It is Lipschitz with constant bounded for fixed $\kappa$, by the strictly
negative radius derivative. The bands can be chosen with inner and outer endpoints having $\rho<r$ and
$\rho>2r$ respectively. Uniformly there $\rho/|X|\to1$. Differentiation gives
$\rho'=\operatorname{sign}(s)c+o(1)$ in normalized $L^1$. Exclude a subset of the bands of length $o(r)$
on which the slopes or this derivative fail to be within a tolerance tending to zero of their limits,
including nondifferentiability and exceptional Lebesgue points. Its radius image has length $o(r)$. For
the remaining radii every root is simple and has the required sign. There is exactly one on each side,
since two crossings of the same sign would require another crossing or a nonsimple root between them.
Roots are interior to the lower arc by the choice of lift.

The derivative of the lower graph with respect to $R$ at fixed $X$ is $\sigma-\kappa-\kappa
X^2/R^2\le-\kappa/2$. Thus coarea and the mean affine blow-up let us select from the remaining radii with
vanishing normalized $L^1$ gradient error on the physical data arc. Pass first to a subsequence of \e{29}
with summable $L^1$ errors. On almost every dilate its sliced gradients converge in $L^1$ to that slice
of $Du$, and the old traces agree across the slice almost everywhere. The old values converge uniformly.
After fixing the radius and a sufficiently late old field, take the polygonal overgraph as close as
needed by the crossing construction of \sref{boundary}. The two extra data pieces have arbitrarily small
normalized length by transversality. Old values vary by at most arclength there. The overgraph has
normalized slope error tending to zero in $L^1$ in the original graph frame, and the two endpoint slopes
converge to the tangent slope. We have a Jordan patch with one lower data arc and one polygonal free arc.
In particular, after choosing a sequence of such radii $R_k\downarrow0$,
we can require the uniform potential errors divided by $R_k$ and the normalized sliced
gradient errors relative to $u$ to be less than $1/k$ for all indices $l\ge l_k$.
Choose the graph approximation after fixing $k,l$ so that its added arc length and
uniform graph error are below $R_k/k$, and its slope errors at the crossings are below
$1/k$ relative to the original slopes. We may also require its integrated slope error
to be below $R_k/k$. This order of choice permits arbitrary sequences $l(k)\ge l_k$
in the next comparison.

\topic{Comparison with the plane} Normalize to $R=1$ and subtract the old base value before rescaling.
The domains tend to the closed lower half of the standard lens. The intrinsic distances in the polygonal
box converge to chord distances on this scale for endpoints in the patch. To verify the upper bound, in
the original graph coordinates the boundary differs uniformly by $o(1)$ from an affine graph on a fixed
enlarged rescaled chart. Move each endpoint vertically down $o(1)$ by a common amount so that the entire
translated chord lies below the graph, and connect back vertically. The lower bound is Euclidean
distance. The data converge to $P=e_X X+e_T T$, and every point of the limiting half-lens has a backward
ray in direction $-e$ meeting its lower arc. For a horizontal direction at height zero use an endpoint.
Consequently \e{x5} converges uniformly in the moving-domain sense to $P$.

Along the lower arc, away from its tips, the old exterior traces tend in $L^1$ to $e$. The new tangential
components equal the data derivatives there. For a limiting arrival of length bounded below there is a
straight final segment of fixed positive length because this part of the lower arc stays away from the
polygonal graph. Saturation and convergence to the plane force direction $e$. Equivalently the minimizing
paths converge to chords by convergence of their lengths, and a straight terminal piece fixes the final
direction. For a coalescing arrival, source and target eventually lie in a small ball
away from the free graph, so their chord is minimizing. The chord lies in the
inward half-plane of the supporting line at the source, and the source normals
converge to the normal at the limiting target.
These alternatives apply to interior traces by approximation from the patch. If $e_T>0$ the strictly
positive inward margin thus gives convergence to $e$ in $L^1$. If $e_T=0$ any opposite normal choice has
limiting error at most $4\kappa$ by the arc slope. Sending the size of the tip neighborhoods to zero is
legitimate for all these \emph{boundary integrals} since the integrands are bounded. The cost of the
exterior join tends to zero or is $O(\kappa^3)$, respectively.

We compare the three terms of \e{x6} with the same terms for $P$ on the limiting half-lens.

\step{1}{Sublevels} By \e{x7} and convergence of the data derivatives in $L^1$, the integrated Euler term
has limsup bounded by the data interval expression for $P$. On the lower parabola the plane restricts to
a convex function of $X$, since $e_T\ge0$. Every nonempty affine sublevel in the half-lens is convex and
reaches the lower arc, with just one strict data interval. Hence the bound is exactly the plane's
integrated Euler term.
\step{2}{Curvature} On the lower arc curvature converges directly and the two corner turns converge by
the endpoint slopes. On the intervening graph subtract the angle of the limiting line in the summation by
parts of \e{x9}. The result is bounded by a constant times the two endpoint angle errors plus $\int_{\rm
graph}|\theta-\theta_{\rm line}|\,ds=o(1)$, because $|\partial_s V|\le1$. This proves convergence of the
signed curvature term, even for arbitrarily many bends.
\step{3}{Boundary flux} On the lower arc $H$ converges in the integral to the plane value up to an error
tending to zero with $\kappa$ in the horizontal case, by uniform continuity. On the free arc parametrized
by arclength, the lengths converge and the endpoints converge. Jensen's inequality in \e{x8} gives
\[
 \int_{\rm free} H\,ds\ \ge\quad
 \ell\, H_+\!\left((V_{\rm end}-V_{\rm start})/\ell\right).
\]
The right side converges to the free integral of the plane, since $e_T\ge0$. This is the direction of
inequality required by the minus sign in \e{x6}.

For the plane the same turning calculation gives $K^-=0$ on the limiting
half-lens. All terms have the desired upper bounds along every such choice of
$l(k)$, so a violating subsequence cannot exist. Thus for any prescribed $\zeta>0$, the full patch and
its join cost at most $\zeta R$ at arbitrarily small selected radii $R$.
For each fixed such $R$ there is an index $i_R$ so that for every $i\ge i_R$
one can choose a sufficiently close overgraph. In the horizontal case first choose $\kappa$ so small that the
uniform-continuity and join errors, including the factor $j\le4k$, fit the tolerance. No gradient
convergence on the corrugated free edge is assumed. The argument bounds the entire patch through \e{x6},
including any concentration approaching the tips.

\section{Global approximation on the closure}\label{global}

\begin{proposition}\label{dense}
Every $u$ admissible for the interior construction admits semialgebraic $v_i$ on
neighborhoods of $\bu$ with locally BV unit gradients such that
\begin{equation}\label{eq:x4}
 v_i\to u\ \text{uniformly on }\bu\text{ and strongly in }X,\qquad
 \limsup_i J(v_i;\bu)\le\lambda(\Omega).
\end{equation}
\end{proposition}
\begin{proof}
Take a subsequence in \e{29} satisfying \e{24}. Fix a small $\eta>0$ for the patching error.
This parameter is independent of the diffuse-energy parameter. We explain the choices for fixed
$\eta$ before sending it to zero.

\topic{Interior jumps} First select finitely many disjoint interior jump lenses by \sref{selection}
covering all but $\eta$ of $\lambda$. They may be required to lie in an open set of area at
most $\eta$ containing $J_p$. The selection uses the blow-up of $u$ at jumps, differentiation of
$\lambda$ there, and Lemma~\ref{lenslemma}. In particular $\lambda(L)/R$ tends to $2j(2a)$ at these
points for the fixed normalized lens, since its boundary cuts the tangent in two points. This step
uses $\lambda$, without assuming $M_u=\lambda$.

For a.e. dilate the old approximants have regular traces and their sliced gradients converge to the
slice of $Du$ by the summability just imposed. Each surviving cost for sufficiently large $l$ can
therefore be taken at most $\lambda(L)+\eta\rho(L)$ and the discarded radii at most
$\eta\rho(L)$, with $\rho=\lambda/(1+\lambda(\Omega))$. Indeed $\rho(L)/R$ tends to a strictly
positive number for each such fixed jump, while $\rho(B_{5R})/R$ stays bounded by differentiation.
This gives \e{23} and permits first fixing the normalized tip radii and cost error as small
fractions of the limiting density. Coarea over dilation factors in $[1,2]$ gives slices whose
normalized gradient errors for $Du$ tend to zero, by the half-ball convergence. Apply the tolerance
argument of \sref{selection}, then truncate the disjoint family in $\lambda$-mass.

If circumscribed closed balls touch, cover the finitely many contacts by additional disks of
arbitrarily small total radius. The sum of the costs so far is at most $\lambda(\Omega)+\eta$.

\topic{The compact remainder} Select the boundary caps disjoint from these fixed interior patches. Their
circumscribed balls have radii $2R$, and each open lens contains boundary length at least $c_\Omega R$ by
the central segment in chart coordinates. Fivefold balls have boundary length at most $C_\Omega R$. Thus
the disjoint selection of \sref{selection} applied to length gives a countable family covering the
boundary up to length zero. Before making this selection take
$\zeta=c_\Omega\eta/(1+\HH(\partial\Omega))$
and $R<\eta$. Disjointness gives $\zeta\sum R\le\eta$. Cover the length-null remainder by open
boundary-centered disks of total radii $<\eta$, then use compactness for a finite subcover. Add the
interior tip and contact disks. Use closed tip balls strictly inside their open repair disks, allowing a
small enlargement in the radius budget. The portion of $\bu$ outside all these preliminary open sets is a fixed
compact set $P_0\Subset\Omega$ with $\lambda(P_0)\le\eta$. Its old cost is at most $C\eta+o(1)$ by
\e{29}.

Here the open sets used for caps are the full lenses. Their intersections
with $\bu$ are inside the artificial boxes, whatever sufficiently close
overgraphs are chosen. The finite subcover may omit some of the initially selected caps. Retain just those
needed and keep all chosen scales and tolerances fixed. Omitted interior tip regions
are covered by the preliminary open repair disks. The old cost estimate is thus applied
to a fixed set before any index is chosen.

Now take \emph{one} sufficiently late old field, apply the disjoint lens operations, then the disk
repairs. Each boundary disk is enlarged by a factor in $(1,2)$ as in \sref{boundary}. After each finite
operation restrict to a smaller neighborhood when necessary. We can take the smaller neighborhood to be a finite union of open boxes
covering $\bu$. The old field remains semialgebraic there,
since the distance, minimization and gluing on the artificial patches are semialgebraic. The polygonal
overgraphs can always be taken strictly inside the preceding neighborhood where required. The physical
boundary is covered by open patches or disks. All new wall and join costs there are counted by the bounds
on the artificial patches. Overlapping operations delete nonnegative old costs, and the last compact
remainder uses the old cost just bounded. This gives $J(v;\bu)\le\lambda(\Omega)+C_\Omega\eta+o(1)$.
Indeed the surviving interior lenses cost at most $\lambda(\Omega)+\eta$,
the caps at most $\eta$, and the repair disks including joins at most
$C_\Omega\eta$. The modifications have area $O_\Omega(\eta)$ by the area budget for
the interior lenses, $\sum R^2\le\eta\sum R$ for the caps and the total radius bound
for the disks. The gradients have unit norm, hence converge strongly in $L^1$ as
$\eta\downarrow0$ and the old index tends to infinity. Equality with the old field
off the modified sets and the common intrinsic Lipschitz bound give uniform convergence
on the compact closure.
\end{proof}

\section{Localized diffuse recovery for BV gradients}\label{kernels}

\begin{lemma}\label{smooth}
Let $K\subset\R^2$ be compact and $v$ eikonal with locally BV gradient on a neighborhood of $K$.
There are smooth approximants on a smaller neighborhood converging locally uniformly
and in $W^{1,1}_{\rm loc}$, whose diffuse energies integrated over $K$ have upper limit
at most $J(v;K)$.
\end{lemma}
\begin{proof}
Write $p=Dv$. We first compute the limiting measure for fixed kernels and then choose
the kernels to match the jumps.

Take a finite smooth nonnegative partition of unity $\phi_i(x)$ on a smaller neighborhood, and even
smooth compactly supported probability kernels $\rho_i$ on the plane. Set $K_x=\sum_i\phi_i(x)\rho_i$ and
\[
 \begin{aligned}
 v_\epsilon(x)&=\int K_x(z)v(x-\epsilon z)\,dz,\\
 P_\epsilon(x)&=\int K_x(z)p(x-\epsilon z)\,dz,\qquad
 A_\epsilon^*(x)=\sum_i\phi_i(x)(\rho_{i,\epsilon}*Dp)(x).
 \end{aligned}
\]
Here the rescaled kernels use the usual area normalization. By local Lipschitz continuity and
cancellation of derivatives of the partition,
$Dv_\epsilon=P_\epsilon+O(\epsilon)$ and $D^2v_\epsilon=A_\epsilon^*+O(1)$.
Translation continuity gives $P_\epsilon\to p$ in $L^1_{\rm loc}$, and the potential
error is locally $O(\epsilon)$. The leading energies are bounded locally by the argument below, so these
errors give $o(1)$ in integrated energy by Cauchy--Schwarz in the scaled norms.

For a jump $y$ with normal $n$ and step field $p^0$ taking values $p^\pm$ on $\{\pm z\cdot n>0\}$, define
\[
 P_y(s)=\int K_y(z)p^0(sn-z)\,dz,\qquad
 C_y(K_y)=\int_{\mathbb R} (|P_y'(s)|^2+(1-|P_y(s)|^2)^2)\,ds .
\]
The leading measures
$(\epsilon|A_\epsilon^*|^2+\epsilon^{-1}(1-|P_\epsilon|^2)^2)\,dx$
converge locally against continuous compactly supported tests to
\begin{equation}\label{eq:x10}
                        C_y(K_y)\HH\rest J_p .
\end{equation}
To verify this, at $|Dp|$-almost every point the rescalings $p(y+\epsilon\,\cdot)$ converge in local
$L^1$ either to a constant or to the step just described, by BV fine properties. For the Hessian square
with test $\psi$, integrate one factor against $Dp$ to get
\[
 \int dDp(y):\int \psi(y+\epsilon z)K_{y+\epsilon z}(z)
                         \epsilon A_\epsilon^*(y+\epsilon z)\,dz .
\]
The last scaled factor equals convolution against differentiated unscaled kernels on the rescaled field,
with weights at the target. It is uniformly bounded and converges uniformly for bounded $z$ to zero at
approximate continuity, and to $P_y'(z\cdot n)\otimes n$ at a jump. Since the jump derivative is
$(p^+-p^-)\otimes n$ times length and $P_y'$ is the jump times the normal marginal of $K_y$, the limiting
integral is the tested first square in \e{x10}.

For the well term put $B_\epsilon=(1-|P_\epsilon|^2)(p+P_\epsilon)$. Then
$B_\epsilon\cdot(p-P_\epsilon)=(1-|P_\epsilon|^2)^2$ almost everywhere. Use the exact vector measure
identity
\[
 (p(x)-p(x-\epsilon z))\,dx
  =\epsilon\int_0^1(T_{\epsilon t z})_\#(Dp\,z)\,dt ,
 \qquad T_a(y)=y+a ,
\]
locally on the support of the test. It follows by testing against smooth functions and the fundamental
theorem of calculus, then holds for bounded Borel tests as a measure identity. The resulting well
integral is
\[
 \int\!\!\int_0^1\!\!\int
   \psi(y+\epsilon tz)K_{y+\epsilon tz}(z)
        B_\epsilon(y+\epsilon tz)\cdot(dDp(y)\,z)\,dt\,dz ,
\]
where the integrations are over $y,t,z$. Dominated convergence after the $z$-integration is valid since
for fixed $t>0$ the shifted unsmoothed field converges in $L^1(dz)$ on the kernel support and the
smoothed part converges uniformly there. Everything is bounded by a constant times $|Dp|$ on a fixed
compact set. At approximate continuity the integrand vanishes in the limit. At a jump, writing
$z_n=z\cdot n$, the factor $z_n\,dt$ integrates the step-model expression over the oriented interval from
$0$ to $z_n$. Integration against $K_y(z)$ multiplies the jump vector by the upper tail of the normal
marginal for $s>0$, or minus its lower tail for $s<0$. This is exactly $p^0(sn)-P_y(s)$. Contraction with
$(1-|P_y(s)|^2)(p^0(sn)+P_y(s))$ gives the second square. This proves \e{x10}, as well as local
boundedness used above.

The normal profile of a jump has constant tangential part and normal part connecting $-a$ to $a$, up to
orientation. Choose normal marginal $(a/2)\operatorname{sech}^2(as)$ and a smooth even probability
density in the tangent direction. The normal profile is $a\tanh(as)$, giving $8a^3/3$. Truncating and
renormalizing the even marginal smoothly approximates this cost, by the exponential tail bounds on the
marginal and the profile defect. There is a countable family of smooth compact kernels achieving the
pointwise infimum $j(2a)$ by taking dense positive parameters, directions and truncation lengths, using
continuity for fixed compact kernels. The lower bound on every profile is obtained by completing the
one-dimensional square.

Minimize first over a finite initial list at each jump, breaking ties by index. For that list, all
mixtures have $C_y\le C_{\rm list}|p^+-p^-|^2$ by the normal marginal formula and the bounded support.
This is integrable against jump length on a compact working neighborhood. Approximate the selected
partition by smooth weights equal to the prescribed vertices of the simplex on disjoint compact subsets
of its classes missing arbitrarily little jump variation. This uses regularity of the finite
jump-variation measure. The same bound controls the missing portion. Dominated convergence for the
decreasing minima, bounded by the first kernel's cost, gives the desired integrated upper bound on $K$.
For fixed weights take the closed-set upper bound in \e{x10}, using a compactly supported cutoff equal to
one near $K$, then diagonalize.
\end{proof}

\section{The free limit and concentration of entropy productions}\label{finish}

\begin{proof}[Proof of Theorem~\ref{main}]
For each $u$ admissible for the interior construction, Proposition~\ref{dense}
and Lemma~\ref{smooth} with $K=\bu$ give $A_+(u)\le\lambda(\Omega)$.
Indeed first choose $v_i$ and then smooth it over a sufficiently small interval
of $\epsilon$ so that both the approximation error and the excess over $J(v_i;\bu)$
are at most $1/i$. Use successive decreasing thresholds tending to zero.
In particular $A_+\le F$ on $X$, hence \e{6} by lower semicontinuity of the
$\Gamma$-upper limit (or by a second diagonal choice).

Conversely, a sequence of finite lower energy gives precisely the hypotheses of the
interior construction by Lemma~\ref{measures}. The restrictions in \e{x4} give
$\bar F(u)\le\lambda(\Omega)$ since $F(v_i|_\Omega)\le J(v_i;\bu)$.
This proves \e{5} by Lemma~\ref{differentiation}. Taking the infimum over sequences
gives $\bar F\le A_-$. Together with \e{6} this proves equality on all of $X$.
By Lemma~\ref{pair} every $u\in\mathrm{AG}_e(\Omega)$ was covered by the first
part of the proof. Conversely Lemma~\ref{measures} puts every $u$ of finite
lower energy in this class. This proves the finiteness criterion and \e{4}.

For the approximants of \e{x4} write $\nu_i=J(v_i;\cdot)\rest\bu$. Any weak limit
of these measures dominates $M_u$ in $\Omega$ by distributional convergence in
\e{3}, lower semicontinuity of variation and $M_{v_i}=J(v_i;\cdot)$ there.
By \e{13} it dominates $\lambda$. The total mass bound in \e{x4} forces
$M_u=\lambda$ and
\begin{equation}\label{eq:46}
 \nu_i\rightharpoonup^*\lambda\qquad\text{on }\bu .
\end{equation}
In particular there is no residual mass at the boundary.
\end{proof}

\topic{Entropy concentration} For any smooth entropy $\Phi$, the BV chain rule and the shorter-arc
estimate of \sref{cones} give $|\operatorname{div}\Phi(Dv_i)|\le C_\Phi\nu_i$. Passing to the limit
and using the rectifiable differentiation argument of \sref{jumps} yields
\[
 \operatorname{div}\Phi(Du)
     =\big(\Phi(p^+)-\Phi(p^-)\big)\cdot n_p\,
          \HH\rest J_p ,
\]
where $n_p$ points from the minus to the plus side. Concentration follows here from the constructed
BV sequence. The measure $m$ extracted from the original sequence may have excess mass.

\section{Which domains admit the clamped data?}\label{admissible}

The only possible gradient trace is $-\nu$. The trace characterization \cite[Theorem~1.1]{Gey}
specializes to the following criterion. The pair $(0,-1)$ is attained by
a $W^{2,2}(\Omega)$ potential if and only if
\begin{equation}\label{eq:x1}
                  \nu\in H^{1/2}(\partial\Omega;\R^2).
\end{equation}
We give the argument to obtain a bounded-gradient lift $G$ for later use.
Each admissible $v$ has finite energy at every fixed $\epsilon>0$ by planar Sobolev embedding.

For necessity, the trace of a $W^{1,2}$ vector field belongs to $H^{1/2}$. In a chart $y=f(x)$ the
derivative of the scalar trace is
$\operatorname{Tr}v_x+ f'\operatorname{Tr}v_y$. This follows by smooth approximation using the Sobolev
extension theorem on a Lipschitz domain, the trace theorem and distributional differentiation on the
parameter interval. Thus $\operatorname{Tr}Dv=-\nu$ almost everywhere.

For sufficiency take the domain below the graph in each chart. Then $f'\in H^{1/2}$ on smaller intervals
because $f'=-\nu_1/\nu_2$ and $\nu_2$ is bounded below there. Conversely $f'\in H^{1/2}$ implies this
regularity of $\nu$ by the Lipschitz
dependence of the normal on the slope. This proves the chart equivalence in
\sref{statement}. Choose an even smooth compactly supported probability density $\rho$ on $(-1,1)$ and
write $b_t(s)=\int\rho(z)b(s-tz)\,dz$. In a small strip put
\[
 X(s,t)=(s,f_t(s)-At),\qquad
 v(X(s,t))=t h_t(s),\qquad h=\frac{A}{\sqrt{1+(f')^2}},\qquad t>0 .
\]
Choose $A>2+2\operatorname{Lip}f$. The coordinates are bi-Lipschitz onto an interior strip covering a
relative neighborhood of the smaller boundary arc, since $|\partial_t f_t|\le\operatorname{Lip} f$. Both
$X$ and $t h_t(s)$ have bounded first derivatives and square integrable second derivatives there. In
detail, each second derivative of $f_t$ is $t^{-1}\int K(z)[f'(s-tz)-f'(s)]\,dz$ for a smooth bounded
compactly supported kernel of zero integral, by integration by parts in $z$. The second derivatives of $t
h_t$ have the same form with $h$ in place of $f'$. Their square integrals are bounded by a constant times
the local fractional seminorm squared on a slightly larger interval, using Cauchy--Schwarz and the
substitution $r=tz$ in $\int t^{-2}|b(s-tz)-b(s)|^2dt$. These estimates and the inverse matrix formula
give $D^2v\in L^2$ in physical coordinates. At Lebesgue points, $X_s\to(1,f')$, $X_t\to(0,-A)$ by
evenness, and $(t h_t)_s\to0,\ (t h_t)_t\to h$. The trace of $Dv$ is $(f',-1)/\sqrt{1+(f')^2}$. These
limits compute the Sobolev trace by pullback to the strip. Glue the finitely many local lifts by a smooth
partition on a neighborhood of the boundary, with an interior cutoff. All scalar traces vanish, so
derivatives of the partition add nothing to the gradient trace. Call the resulting lift $G$. It belongs
to $W^{2,2}\cap W^{1,\infty}$.
This proves sufficiency.

\topic{The obstruction at a corner} If the two one-sided normals at a corner differ, the cross term in
the seminorm dominates
\[
 c\int_0^r\!\!\int_0^r\frac{ds\,dt}{(s+t)^2}=+\infty .
\]
The parameters are arclengths to the vertex. Deleting any finite collection of points from the trace
prescription has no effect. Even a $C^1$ graph can fail \e{x1}. For example take $f'(s)=0$ for $s\le0$
and $f'(s)=|\log s|^{-1/2}$ just to the right of zero. The cross integral dominates a multiple of
$\int_0^r ds/(s|\log s|)$. The example can be localized in a smooth closed boundary by a graph cutoff.

There is also a direct lower bound independent of the trace-space description. In a straight corner of
angle $\omega\in(0,2\pi)$ between radii $r<R$, write $p=Dv$ and denote the constant side normals by
$\nu_0,\nu_1$. Slicing the annular sector gives
\begin{equation}\label{eq:x2}
 \int |D^2v|^2
 \ \ge\ \int_r^R\frac{d\rho}{\rho}
          \int_0^\omega|\partial_\theta p|^2d\theta
 \ \ge\ \frac{|\nu_0-\nu_1|^2}{\omega}\log\frac Rr .
\end{equation}
On almost every circle the endpoint values are the prescribed traces by slicing in a bi-Lipschitz
rectangle. For a right angle this angular Cauchy--Schwarz bound has coefficient $4/\pi$. Sending $r\downarrow0$ at \emph{fixed}
$\epsilon$ proves the obstruction. Allowing a free interval of length $r_\epsilon$ on the two sides
instead would leave the lower bound $(4/\pi)\epsilon\log(R/r_\epsilon)$ in the right-angle example. That
is a different admissible class.

On $\Omega=(0,1)^2$,
\[
 d=\min(x,1-x,y,1-y),\qquad
 J(d;\Omega)=4\frac{\sqrt2}{2}\frac{(\sqrt2)^3}{3}=\frac83.
\]

The four interfaces join the corners to the center. Although $Dd=-\nu$ in the
one-sided sense along each open side, $\mathcal D(d)=+\infty$ on the square.
Whenever \e{x1} fails, the diffuse functionals are all infinite. This settles
the first case of Theorem~\ref{dirichlet}.

\section{The lower bound across the boundary}\label{clower}

Suppose now that \e{x1} holds and $u_i\to u$ strongly in $X$ with finite
clamped lower energy. Pass as in \e{5} to a subsequence of finite energies
converging to that lower limit. The trace map on $X$ gives $\operatorname{Tr}u=0$.
By Theorem~\ref{main} and Lemma~\ref{trace}, $p_{\rm in}=\pm\nu$ a.e. on
$\partial\Omega$. Recall the set $W_{\partial}$ of Theorem~\ref{dirichlet}.

A fixed extension of $G$ suffices to handle the determinant correction in \e{8}.
Its well energy outside the domain could be large, so we subtract its exterior
production before estimating the variation.

Extend $G$ by the Sobolev extension theorem to $W^{2,2}$ in a larger ball. Glue the diffuse potentials to
this fixed extension outside $\Omega$. Both first and zeroth order traces agree, so these glued functions
are $W^{2,2}$ in the ball. On the exterior the polynomial divergence pair is now a fixed $L^1$ field, say
$f_{\rm out}$. We do not charge its diffuse energy. For compact tests in the ball the determinant
correction from the interior tends to zero, since it equals the correction for the glued function minus
the fixed exterior determinant times $2\epsilon$. The first tends to zero by the double-divergence
formula \e{9} and the exterior determinant is integrable. Polynomial convergence on the whole ball follows as
in \sref{lower}. Thus, if $P$ denotes the limiting glued gradient and $\boldsymbol\Phi$ the polynomial
pair,
\[
 \big|\operatorname{div}\boldsymbol\Phi(P)
            -\mathbf{1}_{\rm out}f_{\rm out}\,dx\big|\le m
\]
in the ball, with $m$ supported on $\bu$. The exterior gradient has the prescribed mean trace at
length-almost every boundary point by the Sobolev trace theorem. The same applies to its polynomial
fields. Indeed $DG\in W^{1,2}$ on the larger ball gives $DG\in L^s$ for all finite $s$ locally there, and
the cubic fields belong to $W^{1,r}$ locally for $1<r<2$. Smooth approximation of the lift and continuity
of traces identify their traces with the polynomial fields at $-\nu$. The interior gradient has the
one-sided mean trace of Lemma~\ref{trace}. Rescale and differentiate on the rectifiable boundary, whose
tangent exists almost everywhere. The density of the variation is $8/3$ on $W_{\partial}$ and zero on the
remaining boundary, since the exterior $L^1$ term has zero linear density almost everywhere there. The
interior measure bound of Lemma~\ref{measures} together with Theorem~\ref{main} now gives the measure
inequality
\begin{equation}\label{eq:clower}
 m\ \ge\ \lambda+\tfrac83\HH\rest W_{\partial}\qquad\text{on }\bu .
\end{equation}
This proves the lower bound, including the infinite cases by trace continuity
and the free lower bound.

\section{Means and fluxes in a graph chart}\label{graph}

For the upper bound let $u$ be of finite free energy with zero scalar trace,
and let $d(x)=\dist(x,\partial\Omega)$ in $\Omega$, $q=Dd$. The segment to a
nearest boundary point is interior except for its endpoint, so $|u|\le d$.
We will use
\[
        p=Du,\qquad g=d-u\ge0,\qquad C=\{x\in\Omega:g(x)=0\}.
\]
The set $C$ is always taken inside the open domain.

We record details of the boundary convention used below. In a fixed graph chart
\[
 Z(s,t)=(s,f(s)-t),\qquad
 \ell(s)=\sqrt{1+f'(s)^2},\quad q_0(s)=(f'(s),-1)/\ell(s)
\]
the interior is $t>0$, the Jacobian is one and $c t\le d(Z(s,t))\le t$ on smaller charts for small
positive $t$. For a bounded field $b$ with strong one-sided mean trace $b_0$,
\begin{equation}\label{eq:x24}
 \lim_{h\downarrow0}\frac1h\int_I\int_0^{C h}
               |b(Z(s,t))-b_0(s)|^j\,dt\,ds=0
\end{equation}
for every fixed $C$, compact subinterval $I$ and finite $j\ge1$. Average over nearby base parameters $s'$
with $|s-s'|<h$, insert $b_0(s')$, use the mean trace on balls of radius $C' h$ and translation
continuity of $b_0$. This also implies the same normalized vanishing for differences $b(x+h z)-b(x)$ on
strips of thickness $O(h)$ where both points are interior, for bounded $z$, by translating the base
variable. At almost every base point,
\begin{equation}\label{eq:x25}
  d(Z(s,h a))/h\to a/\ell(s),\qquad
  u(Z(s,h a))/h\to
       \begin{cases}a/\ell(s)&p_{\rm in}=q_0,\\
                    -a/\ell(s)&p_{\rm in}=-q_0
       \end{cases}
\end{equation}
for bounded $a\ge0$. The first is distance convergence to the tangent line, the second is the unique
plane blow-up of Lemma~\ref{trace} for zero scalar trace. Nearest points to targets approaching such a
base point stay local and their rescaled segments converge to normal segments away from the limiting
line. This gives the one-sided mean trace $q_0$ for $q$, by discarding a strip of arbitrarily small
relative area.

A bounded vector field with interior measure divergence of finite total mass and such a mean trace
satisfies the following integration formula for a Lipschitz scalar $\phi$,
\begin{equation}\label{eq:gauss}
 \int_\Omega\phi\,d\operatorname{div} b+\int_\Omega b\cdot D\phi\,dx
    =\int_{\partial\Omega}\phi\,b_0\cdot\nu\,ds .
\end{equation}
In a graph chart test with a cutoff linear in $t/h$ on $0<t<h$, first cutting off an arbitrarily small
further inner strip if necessary. The derivative is $(f',-1)/h$ there. Formula \e{x24} gives the normal
term with the surface factor $\ell$. A finite partition proves the assertion. Continuous Lipschitz tests,
including the clipping weights, follow by uniform approximation and bounded-gradient mollification in the
interior.

\section{The distance and the contact set}\label{contact}

\topic{Finite wall mass of the distance} The distance is locally semiconcave on $\Omega$ by its
supporting cones, so $q\in BV_{\rm loc}$. In each smaller boundary chart it takes values in a fixed
closed arc strictly inside an open semicircle. Indeed the interior nearest ball is tangent at a graph
point, and the exterior cone of directions $(v_1,v_2)$ with $v_2>L|v_1|$, $L=\operatorname{Lip}f$, cannot
enter that ball. Thus $q\cdot v\le0$ on this cone and $-q_2\ge(1+L^2)^{-1/2}$. The jump sign of $d$ is
concave. Use the entropy $\Psi$ of \sref{cones} on a slightly larger proper arc to obtain
\[
 -\operatorname{div}\Psi(q)\ \ge\ \tfrac14 J(d;\cdot)
\]
there in the interior. Testing with an interior cutoff approaching the graph, with bounded integrated
derivative, gives finite mass up to the graph on smaller patches. A finite cover gives
$J(d;\Omega)<\infty$, and every smooth entropy of $q$ has finite variation of its divergence by the
shorter-arc bound and local BV, all dominated up to constants by $J(d;\cdot)$. Thus $d$ has finite free
limit. This argument does not require \e{x1}.

\topic{When two folds coincide} At length-almost every point of $C$, compare blow-ups of $u\le d$ based
at their common value. The upper model is a plane or the minimum of two unit planes. The lower model is a
plane along subsequences at a vanishing-oscillation point, or a two-plane wedge. If the upper model is a
nontrivial minimum, the lower one must be the identical minimum. In fact each upper slope must belong to
the convex hull of the lower slopes by separation of linear functions, and a unit vector in a chord of
the unit circle is an endpoint. A nontrivial maximum cannot lie below a plane touching at the origin. If
the upper model is a plane with slope $q$, the only nontrivial possibility below it is $\min(q\cdot
x,p'\cdot x)$. In particular
\begin{equation}\label{eq:x12}
                J(d;C)=\lambda(C\cap J_q).
\end{equation}
At the other jumps on $C$, the lower potential departs from an approximately affine upper plane. The next
estimate controls precisely this case.

\section{The cost of a cut in the interior}\label{clocal}

The potentials $\min(d,v_i+t)$ with $v_i$ from Theorem~\ref{main} will carry
a new wall on $\{d-v_i=t\}$. Averaging over $t$ contributes an extra factor
of the jump amplitude by coarea. This leads to the fourth power in the
following estimate.
\begin{lemma}[Averaged clipping]\label{clipping}
For $u$ of finite free energy and zero trace on a bounded Lipschitz
domain, the following measures converge weakly on $\bu$.
\begin{equation}\label{eq:x13}
 \mu_\delta:=\frac{\mathbf1_{0<g<\delta}}{3\delta}|q-p|^4\,dx
 \ \rightharpoonup^*\,
 \lambda\rest(C\setminus J_q)+\tfrac83\HH\rest W_{\partial}.
\end{equation}
\end{lemma}
The proof occupies this section and \sref{strip}. It does not require
\e{x1}. The scalar estimate below excludes excess. The two polynomial
fluxes will recover the opposite inequality, including the boundary part.

Write $\chi_\delta=(1-g/\delta)_+$. We first prove, for
$0\le\phi\in C_c^\infty(\Omega)$,
\begin{equation}\label{eq:x26}
 \limsup_{\delta\downarrow0}
 \int\phi\,d\mu_\delta\le\int_{C\setminus J_q}\phi\,d\lambda .
\end{equation}

Since $q\cdot Dg=|q-p|^2/2$, integration by parts gives
\begin{equation}\label{eq:x14}
 \frac{1}{2\delta}\int_{0<g<\delta}\phi |q-p|^2\,dx
  =\int\phi\chi_\delta\,d\operatorname{div}q
    +\int\chi_\delta q\cdot D\phi\,dx
  \le \|\phi\|_\infty |Dq|(\operatorname{supp}\phi)\sqrt{2}+\|D\phi\|_1 .
\end{equation}
The gradient of $g$ vanishes a.e. on each level. The bound is local, as it must
be since the total variation of $q$ near the boundary is not controlled.

\topic{An entropy for two states} For $N\ge2$ take the Fej\'er kernel
\[
 K_N(\theta)=N^{-1}\left|\sum_{j=0}^{N-1}e^{ij\theta}\right|^2,
 \qquad b_N'=\tfrac43(K_N-1).
\]
There is a periodic trigonometric polynomial primitive $b_N$ since $K_N$ has mean one. Set
$Y=(1-\cos\theta)b_N(\theta)$. With $q$ fixed and $p$ obtained by rotating $q$ through $\theta$, put
\[
              B_N(q,p)=Y'(\theta)p-Y(\theta)p^\perp .
\]
This is a smooth finite trigonometric polynomial in both angles. It vanishes on the diagonal and its
angular derivative in the second variable is $(Y''+Y)p$, so it is an entropy there. Direct contraction
gives
\begin{equation}\label{eq:x15}
 \begin{split}
 B_N(q,p)\cdot(q-p)
   &=-(1-\cos\theta)^2 b_N'(\theta)
     =\tfrac13(1-K_N(\theta))|q-p|^4,\\
 \tfrac13|q-p|^4-\tfrac4{3N}|q-p|^2
   &\le B_N(q,p)\cdot(q-p)\le\tfrac13|q-p|^4 .
 \end{split}
\end{equation}
Indeed $|q-p|^2K_N(\theta)=4\sin^2(N\theta/2)/N$. The \emph{upper} inequality at every angle avoids any
integrability assumption on the linear variation of $Du$.

\topic{The derivative in the first state}
For fixed $N$ expand $B=B_N(q,p)$ as a finite sum of $h(q)\Phi(p)$ by
Fourier expansion in the first angular variable. Each $\Phi$ is an entropy
by linearity, and $h(q)$ is locally BV. The divergence of each product is
a locally finite measure. Indeed, after mollifying $h(q)$ locally, its two
product-rule terms are bounded on compact subsets by the supremum of
$h$ times the variation of $\operatorname{div}\Phi(p)$ and by the supremum
of $\Phi$ times the variation of $h(q)$ on slightly larger sets.
We claim the signed inequality
\[
 (\operatorname{div} B)\rest C\ \le\ \lambda\rest(C\setminus J_q).
\]
On $J_q\cap C$ both models coincide by the contact argument of \sref{contact}.
The two traces of $B$ are zero, so differentiation as in \sref{jumps}
gives zero on this set. We treat the rest of $C$ using the product rule
just described.

Off $J_q$ the first term of the product rule for $h(q)\Phi(p)$ has the precise coefficient $h(q^\#)$ on
the jumps of $p$, by BV approximate continuity at length-almost every point off $J_q$. For the second
term, on $C\setminus J_q$ at diffuse $|Dq|$-almost every point, $q$ has an approximate value $q^\#$ and
$p$ has the same approximate value except possibly on $J_p$, a set of zero diffuse $|Dq|$-mass. Indeed
diffuse BV variation ignores length-null sets and countably rectifiable curves. At a point with vanishing
mean oscillation of $p$, any subsequential unit plane must agree with the touching upper plane, hence
there is a unique approximate value. In the mollified pairing the convolution of the test times $\Phi(p)$
therefore converges there to its precise value. No contribution from the complementary part of $D h(q)$
can migrate onto this set in the limit, since its weak limits are dominated by a constant times the
variation restricted to the complementary part, by convolution of continuous tests. The diffuse chain
rule now gives the contraction of the first angular derivative of $B_N$ with the angle derivative of $q$.
On the diagonal the contraction vanishes because the former is parallel to $q^\#$, while the latter is
perpendicular to $q^\#$ by symmetry and the unit constraint.

More explicitly, the diffuse derivative of $q$ has the form
$(q^\#)^\perp\otimes\zeta$ by the BV chain rule for $|q|^2=1$,
where the vector measure $\zeta$ is parallel to $(q^\#)^\perp$ by Hessian symmetry.
On differentiating $B_N(q,q)=0$, the first angular derivative is the negative
of the second, a multiple of $q$. Hence its pairing with $\zeta$ vanishes.

At a remaining jump the two lower slopes are $q$ and $p'\ne q$. The normal
from the $q$-side to the $p'$-side is $(q-p')/|q-p'|$ since the lower
potential is a minimum. Its flux density is
\[
 \frac{B_N(q,p')\cdot(q-p')}{|q-p'|}\le j(|q-p'|)
\]
by \e{x15}. All length-null exceptions are invisible to the divergence.
This proves the claim.

Testing with $\phi\chi_\delta$ gives
\[
 \frac1\delta\int_{0<g<\delta}\phi B\cdot(q-p)\,dx
  =\int\phi\chi_\delta\,d\operatorname{div} B+
      \int\chi_\delta B\cdot D\phi\,dx .
\]
As $\delta\downarrow0$ the first term tends to the integral of $\phi$ over
$C$ against the divergence. The second vanishes, since $q=p$ a.e. on $C$.
By \e{x14} the error in using \e{x15} to bound $\int\phi\,d\mu_\delta$
is at most $C_\phi/N$, uniformly in $\delta$. Letting $N\to\infty$ proves \e{x26}.

\section{Clipping near a Lipschitz boundary}\label{strip}

A fixed interior test misses any cost that moves towards the graph. The strip
$d<A\delta$ can be evaluated directly from the trace. The issue is to exclude
a loss in the intermediate region $A\delta<d<r$ as $r\downarrow0$.

\topic{Large discrepancies} We bound the total mass in \e{x13} by supplementing \e{x26} with a boundary estimate. In the
next argument one first fixes a positive chord threshold $\kappa_0$, unrelated to the earlier shape
parameter. For $A$ sufficiently large depending on this threshold,
\begin{equation}\label{eq:x27}
 \lim_{r\downarrow0}\limsup_{\delta\downarrow0}\frac1\delta
 \left|\{A\delta<d<r,\ 0<g<\delta,\ |p-q|\ge\kappa_0\}\right|=0 .
\end{equation}
The reason is that a large slope discrepancy at a near contact forces oscillation of the \emph{lower}
gradient over a ball of radius comparable to $\delta$.

Apply \e{x28} to the polynomial pair at $p$. Fix $L=4/\kappa_0$ (decrease $\kappa_0$ to at most one),
take $A>16L^2$, and let $h=\delta z,\ |z|\le2L$. Use a distance cutoff equal to one on $A\delta<d<r$,
vanishing for $d<A\delta/2$ and $d>2r$, with reciprocal-width derivative bounds. All shifts stay in
$\Omega\cap\{d<3r\}$ for small $\delta$. At the outer transition the derivative error tends to zero for
fixed $r$ by translation continuity. At the inner transition it tends to zero by \e{x24}. The determinant
lower bound gives
\[
 \limsup_{\delta\downarrow0}\frac1\delta
 \int_{A\delta<d<r}\!\!\int_{|z|\le2L}
                |p(x+\delta z)-p(x)|^4 dz\,dx
       \le C_L M_u(\{0<d<3r\}).
\]
One can integrate the error terms first by bounded convergence in $z$, since normalized strip areas are
bounded. Only the interior measure on the right is used.

At a point of the set in \e{x27} with the gradients defined, put $v=(p(x)-q(x))/|p(x)-q(x)|$. A
nearest-point cone gives
\[
 d(x+L\delta v)\le d(x)+L\delta q(x)\cdot v+ (L\delta)^2/d(x)
\]
by the distance Hessian on the chord or the square root inequality. Since $u\le d$ and $L\kappa_0=4$, the
plane based at $x$ of slope $p(x)$ exceeds $u(x+L\delta v)$ by at least $\delta$. The inner integral in
the preceding display is therefore at least $c_L>0$. Otherwise rescale to $B_{2L}$ and use the $W^{1,4}$
Morrey bound for the oscillation of the difference from that plane, which is zero at the base point. This
proves \e{x27}.

\topic{The inner strip} For every continuous weight $\phi$ on the closure and $A>1$, \e{x24}--\e{x25} give
\begin{equation}\label{eq:x29}
 \begin{split}
 \lim_{\delta\downarrow0}\int_{d<A\delta}\phi\,d\mu_\delta
       &=\tfrac83\int_{W_{\partial}} \phi\,ds,\\
 \lim_{\delta\downarrow0}
  \frac1\delta\int_{\{0<g<\delta,\ d<A\delta\}}\phi\,B\cdot(q-p)\,dx
       &=-\int_{\partial\Omega}\phi\,B_{\rm in}\cdot\nu\,ds ,
 \end{split}
\end{equation}
where $B=\Psi(q)-\Psi(p)$ for any fixed smooth entropy. Work in chart variables $t=\delta a$. The
$a$-range is bounded by $A/c$. At correct traces the gradient differences tend to zero in the integrated
sense regardless of the zero-level indicator. At reversed traces $g/\delta\to 2a/\ell(s)$, so
$0<a<\ell(s)/2$ contributes, with chord two and $q-p\to2q_0$. Endpoints have parameter measure zero. This
gives both identities including the surface Jacobian.

\topic{Small discrepancies} In each of finitely many smaller boundary charts fix the proper-arc entropy
of \sref{contact}. Choose $\kappa_0>0$ small enough that for $|q-p|<\kappa_0$ both states belong to its
enlarged arc. Then
\[
 B\cdot(q-p)\ge |q-p|^4/12
 \quad\text{for }|q-p|<\kappa_0,\qquad
 |B\cdot(q-p)|\le C|q-p|^4\quad\text{always}.
\]
The interior divergence of $B$ is a finite signed measure by \sref{contact} and \sref{finish}. Take
nonnegative boundary chart partition weights multiplied by a Lipschitz cutoff equal to one on $d<r$, zero
for $d>2r$, denoting one product by $\phi_r$. Formula \e{gauss} gives
\[
 \frac1\delta\int_{0<g<\delta}\phi_r B\cdot(q-p)
   =\int\phi_r\chi_\delta\,d\operatorname{div}B
       +\int\chi_\delta B\cdot D\phi_r
       -\int_{\partial\Omega}\phi_r B_{\rm in}\cdot\nu .
\]
For fixed $r$ the middle term tends to zero, as $B=0$ almost everywhere on $C$. Subtract the second
identity of \e{x29}, which cancels the boundary term. On the remaining strip the large discrepancies have
negligible contribution in the iterated limit by \e{x27}. The small ones have the positive lower bound
just proved. The first term is bounded by $|\operatorname{div} B|(\{0<d<2r\})$, tending to zero as
$r\downarrow0$. Summing the finite partition,
\[
       \lim_{r\downarrow0}\limsup_{\delta\downarrow0}
                   \mu_\delta(\{A\delta\le d<r\})=0 .
\]
Distance levels have zero area by the eikonal constraint. Applying \e{x26} with cutoffs equal to one on
$d\ge r$ and using the first identity in \e{x29} gives
\[
 \limsup_{\delta\downarrow0}\mu_\delta(\bu)
 \le \lambda(C\setminus J_q)+\tfrac83\HH(W_{\partial}).
\]
No global bound on $|Dq|$ has entered the argument.

\topic{The matching lower bound}
To see why the two contributions are forced, form the vector measure with components
\[
 d\omega_{\delta,j}
  =\frac{\mathbf1_{0<g<\delta}}{\delta}
      (\Phi_{n_j}(q)-\Phi_{n_j}(p))\cdot(q-p)\,dx,\qquad j=0,1 .
\]
For any distinct unit states the calculation in \e{12} with normal
$(q-p)/|q-p|$ gives $|\omega_\delta|=\mu_\delta$, also valid at coincidence
where both densities vanish.
Apply \e{gauss} to the flux differences with test $\phi\chi_\delta$.
The term involving $D\phi$ vanishes in the limit since $p=q$ a.e. on $C$.
The interior vector limit is $(\mu_d-\mu_u)\rest C$, by dominated convergence.
The two productions agree on $C\cap J_q$ by \sref{contact}, and $\mu_d$ is
carried by $J_q$. Thus the variation of the difference on $C$ is
$\lambda\rest(C\setminus J_q)$. The boundary term is the negative outward
flux difference, of variation $\tfrac83\HH\rest W_{\partial}$ by \e{12}.
These calculations hold for smooth tests on the closure and hence for
continuous tests by the mass bound just proved. Lower semicontinuity of variation
forces every weak limit of $\mu_\delta$ to dominate the right hand side
of \e{x13}. Equality of masses proves Lemma~\ref{clipping}.\qed

\section{Selecting the clipping level}\label{clip}

Take the approximants $v_i$ of Proposition~\ref{dense}. By \e{46} their wall measures on $\bu$
converge to $\lambda$ with no boundary mass. Fix $0<\sigma<1$ and average in $t\in(\sigma\delta,\delta)$ the eikonal
potentials
\[
                     z_{i,t}=\min(d,v_i+t).
\]

For all sufficiently large $i$ they equal $d$ in a collar of positive width,
uniformly in this interval of $t$, by uniform convergence of $v_i$ to zero
on the boundary. Indeed $|v_i|$ is bounded by $\sup_{\partial\Omega}|v_i|+d$
using a segment to a nearest boundary point.
Write $g_i=d-v_i$. Coarea and BV gluing on a countable interior exhaustion
give locally BV gradients for a.e. threshold. The old costs are those of $v_i$
on $\{g_i>t\}$ and $d$ on $\{g_i<t\}$. Almost every level misses the old
jump sets up to length zero, by their $\sigma$-finite length, and the
remaining exceptional points for approximate continuity are length-null.
On the reduced boundary of the cutting set the new cost is the cube of the
difference of the two approximate gradients divided by three. Its average
over the thresholds is therefore
\begin{equation}\label{eq:x16}
 \frac1{3(1-\sigma)\delta}
       \int_{\sigma\delta<g_i<\delta}|Dd-Dv_i|^4\,dx .
\end{equation}
One factor of the chord in \e{x16} comes from $|Dg_i|$.

Let $i\to\infty$ first. The old costs are integrated with continuous piecewise linear weights in $g_i$,
the fractions of thresholds below and above $g_i$. These converge uniformly to the corresponding weights
in $g$. Use weak convergence of the wall measures and the finite fixed distance measure. In \e{x16} use
strong gradient convergence and uniform convergence of $g_i$, since $Dg=0$ almost everywhere on the two
endpoint levels. As $\delta\downarrow0$, the old costs tend to $\lambda(\Omega\setminus C)+J(d;C)$. The
new cost after the first limit is the mass of
$(\mu_\delta-\sigma\mu_{\sigma\delta})/(1-\sigma)$, since $Dg$ vanishes a.e. on the endpoint
levels. By \sref{strip} this tends to the right side of \e{x13} at fixed $\sigma$.
Together with \e{x12} this gives exactly the cost in Theorem~\ref{dirichlet} on average.

Select a threshold with cost at most the average plus a vanishing error along a diagonal of these
choices. The selected potentials converge uniformly to $u$, since $u\le d$, and strongly in gradients by
equality of unit norms and weak convergence.

In particular there is a sequence of eikonal potentials $z_j$ with locally
BV gradients, each equal to $d$ on its own interior collar, such that
\begin{equation}\label{eq:sharpclip}
 z_j\to u\text{ in }X,\qquad
 \limsup_j J(z_j;\Omega)\le\lambda(\Omega)+\tfrac83\HH(W_{\partial}).
\end{equation}
Each has finite wall cost. It remains to smooth such a potential while
imposing the two traces exactly.

\section{Summable distance estimates from the fractional trace}\label{fractional}

The distance may have ridges arbitrarily close to the boundary. A bound
on the variation of $q=Dd$ on each dyadic strip need not be summable.
We gain a power of the width by measuring variation relative to a
different constant normal on each ball. Two ingredients make this possible.
The interior tangent ball compares its normal with a local average of
the graph slope. Semiconcavity then converts the mean error into a
weighted variation bound.

\topic{Comparison on a ball}
Assume \e{x1}. For small $r>0$ cover $\{r/4<d<4r\}$ by balls $B$ of
radius $r/64$ with centers there, separated by $r/64$. Use a maximal
separated set. There are $O(1/r)$ balls, by the area bound for the
strip. Each concentric ball $B^*$ of radius $r/8$ lies in a graph
chart as in \sref{graph}, with room to spare. In that chart take an
interval $I_B$ centered at the first coordinate of the center, of
length $20r$. In each chart these intervals have bounded overlap.
Indeed the centers above any one parameter within horizontal distance
$10r$ lie within $O(r)$ of the corresponding graph point, by the
Lipschitz bound and the existence of a nearest point within $4r$.
Put $m_B=|I_B|^{-1}\int_{I_B} f'$ and $e_B=(m_B,-1)/\sqrt{1+m_B^2}$. We claim
\begin{equation}\label{eq:x30}
             \sum_B\int_{B^*}|q-e_B|^2\,dx=o(r^2).
\end{equation}

Fix $B$ and abbreviate $m=m_B$, $e=e_B$, $I=I_B$. At a point $x$ of
differentiability in $B^*$ let $D=d(x)$ and let $(b,f(b))=x-Dq(x)$.
Compare this point with $x-De$ on the same circle. Since the open ball
of radius $D$ about $x$ is interior, for $s=x_1-De_1$ we have
$f(s)\ge x_2-De_2$. Both $s,b$ belong to $I$. As $s-b=D(q_1-e_1)$,
\[
 \tfrac12 D|q-e|^2
 \le D\big(q_2-e_2-m(q_1-e_1)\big)
 \le f(s)-f(b)-m(s-b)
 \le |s-b|\,\mathcal M_I(f'-m)(s).
\]
Here $\mathcal M_I$ is the uncentered Hardy--Littlewood maximal operator
on the interval. The first inequality follows from
$(-m,1)=-\sqrt{1+m^2}\,e$. At fixed $x_2$ the map $x_1\mapsto s$ is bi-Lipschitz
since $|e_1|$ is bounded away from one and $d$ is $1$-Lipschitz.
This change of variables avoids any regularity assumption on the
nearest point projection.
Thus $|q-e|\le 2\mathcal M_I(f'-m)(s)$ and the $L^2$ maximal inequality
on horizontal slices gives
\[
 \int_{B^*}|q-e|^2\,dx
 \le C r\int_I |f'-m|^2
 \le C r^2\int_I\int_I\frac{|f'(s)-f'(b)|^2}{|s-b|^2}\,db\,ds.
\]
The last step uses the identity for the variance about the average.
The sum of the double integrals tends to zero by bounded overlap and
absolute continuity of the fractional integral on $|s-b|\le20r$.
This proves \e{x30}.

\topic{Comparison at fixed depth}
For a fixed compact parameter interval $I$ in a chart, a pointwise
comparison with the tangent gives, for almost every small $t>0$,
\[
 \int_I |q(Z(s,t))-q_0(s)|^2 ds\le C t^{1/2}.
\]
Indeed put $e(s,t)=\int_{s-t}^{s+t}|f'(b)-f'(s)|\,db$. On this interval the graph differs from its
tangent at $s$ by at most $e(s,t)$ at differentiability points. A nearest point has horizontal
displacement at most $t$, and the foot on the affine tangent line does too. Comparing the two distances
gives
$|d(Z(s,t))-t/\ell(s)|\le e(s,t)$. The vector from a nearest graph point to $Z(s,t)$ has scalar product
with $q_0(s)$ within $e(s,t)$ of $t/\ell(s)$. Therefore $1-q\cdot q_0\le 2e(s,t)/(ct)$. Finally
\[
 \int_I e(s,t)\,ds
 \le (2t|I|)^{1/2}
     \left(\int_I\int_{|b-s|\le t}|f'(b)-f'(s)|^2\,db\,ds\right)^{1/2}
 \le C t^{3/2}[f']_{H^{1/2}},
\]
using a slightly larger chart interval.

\topic{Variation relative to a normal}
Return to the ball $B$ and the constant $e=e_B$.
For $k=1,2,3$ set $T_k(z)=|z-e|^{k-1}(z-e)$, taking $T_1(z)=z-e$.
On $B^*$ we have $Dq\le (C/r)\mathrm{Id}\,dx$ as symmetric matrix
measures by the supporting distance cones. Consequently
\[
 |D(T_k(q))|\le -k\operatorname{div} T_k(q)
                  +\frac{C_k}{r}|q-e|^{k-1}\,dx .
\]
Indeed $A=DT_k(z)$ has eigenvalues between $w=|z-e|^{k-1}$ and $kw$.
For a positive semidefinite matrix $H$,
$|AH|\le kw\operatorname{tr}H\le k\operatorname{tr}(AH)$.
Apply this to the negative part of the Hessian and use the upper bound
on the positive part. This proves the diffuse inequality by the BV
chain rule. At a jump replace $A$ by its average on the segment between
the traces. This average satisfies the same eigenvalue bounds with
$w$ averaged on that segment, and the jump Hessian is negative
semidefinite. Also
$|T_k(z)-T_k(z')|\ge c_k|z-z'|^k$. Indeed project the integral
of $A(z'+t(z-z'))(z-z')$ onto the direction of $z-z'$ for $z\ne z'$.
On at least half the segment the distance to $e$ is at least $|z-z'|/4$.

Test the inequality with a cutoff supported in $B^*$, equal to one
on the concentric ball $B'$ of radius $r/12$, with derivative bounded
by $C/r$. Since $|q-e|\le2$, this gives
\[
 |D(T_k(q))|(B')\le \frac{C}{r}\int_{B^*}|q-e|^{k-1}\,dx .
\]
Use $k=1$ for ordinary variation and $k=3$ for the cubic jumps.
Summation using \e{x30}, followed for the jumps by dyadic summation
toward the boundary, gives
\begin{equation}\label{eq:x31}
  |Dq|(\{r/4<d<4r\})\le C,\qquad J(d;\{0<d<r\})=o(r).
\end{equation}
For $|h|\le r/16$, all segments from $x\in B$ to $x+h$ lie in $B'$.
With $k=2$ the BV translation inequality bounds
$\int_B|q(x+h)-q(x)|^2\,dx$ by $C|h|\,|D(T_2(q))|(B')$.
Summing and applying Cauchy--Schwarz to \e{x30} with
$\sum_B |B^*|=O(r)$ yields
\begin{equation}\label{eq:x32}
       \int_{r<d<2r}|q(x+h)-q(x)|^2\,dx
                    \le |h|\,o(r^{1/2}) .
\end{equation}
The little-oh is uniform in the indicated translations. Only a positive
power of $r$ will be needed below.

\section{Diffuse recovery with both traces fixed}\label{recover}

\begin{proof}[Conclusion of the proof of Theorem~\ref{dirichlet}]

Fix an eikonal potential $z$ with locally BV gradient and finite wall mass from the threshold selection
in \sref{clip}. It equals $d$ on $0<d<r_0$ for some fixed $r_0>0$. We prove the localized diffuse upper
bound
\begin{equation}\label{eq:x33}
          \limsup_{\epsilon\downarrow0}
                     A_\epsilon^D(z_\epsilon)\le J(z;\Omega),
           \qquad z_\epsilon\to z\quad\text{in }W^{1,1}.
\end{equation}
Take one even nonnegative smooth probability kernel $\rho$ supported in the unit ball. Where $d>\epsilon$
and the full convolution lies in this collar set $d_\epsilon=\rho_\epsilon*d$. For $r\ge16\epsilon,\
2r+\epsilon<r_0$,
\begin{equation}\label{eq:x34}
 \int_{r<d<2r}\left(\epsilon|D^2d_\epsilon|^2+
               \epsilon^{-1}(1-|Dd_\epsilon|^2)^2\right)
 \le C r^{1/2}.
\end{equation}
Indeed subtract $q(x)$ under the differentiated convolution and use Cauchy--Schwarz. The variance
$1-|Dd_\epsilon|^2$ lies in $[0,1]$ and is bounded by the convolution average of $|q(x-\epsilon
y)-q(x)|^2$. Both energies are bounded after integration by $C/\epsilon$ times the average of the squared
increments in \e{x32} against a bounded kernel on the unit ball. This proves \e{x34}. Summing on dyadic
strips from a fixed multiple of $\epsilon$ up to $r_1\ll r_0$ costs at most $C r_1^{1/2}$ by geometric
summation.

\topic{The transition to the lift} Near the physical boundary use the fixed lift $G$ from
\sref{admissible}, with $DG$ bounded, $D^2G\in L^2$, trace zero and gradient trace $q_0$. On every
fixed-width multiple of $\epsilon$, \e{x24} for $q,DG$ gives
\begin{equation}\label{eq:x35}
 \int_{0<d<C\epsilon}|q-DG|^2=o(\epsilon),\qquad
 \int_{0<d<C\epsilon}|d-G|^2=o(\epsilon^3).
\end{equation}
For the second inequality integrate the vertical derivative from the common zero graph trace and use the
first on a slightly wider strip. On $20\epsilon<d<60\epsilon$ the corresponding estimates hold with
$d_\epsilon,Dd_\epsilon$ in place of $d,q$. For the gradients this follows by \e{x24} for translated
points. For values use evenness to subtract the affine term in
\[
 d_\epsilon(x)-d(x)
  =-\epsilon\int \rho(y)\int_0^1
          [q(x-t\epsilon y)-q(x)]\cdot y\,dt\,dy.
\]
Jensen and \e{x24} give the required little-oh estimate. Also
$\epsilon\int_{20\epsilon<d<60\epsilon}|D^2d_\epsilon|^2=o(1)$
by subtracting $q(x)$ as in \e{x34}.

Choose a smooth scalar cutoff zero for $d\le 24\epsilon$, one for $d\ge 48\epsilon$, with derivatives of
order $j=1,2$ bounded by $C\epsilon^{-j}$. For instance convolve the indicator of $\{d>36\epsilon\}$ with
a kernel of radius $\epsilon$, extending the indicator by zero. Blend from $G$ to $d_\epsilon$ using this
cutoff. It imposes both traces exactly. The second derivative terms from the cutoff have scaled squared
integrals bounded by
\[
 C\epsilon^{-1}\int |DG-Dd_\epsilon|^2
       + C\epsilon^{-3}\int |G-d_\epsilon|^2=o(1)
\]
on the transition. The term from $G$ costs at most $\epsilon\|D^2G\|_2^2$. The blended gradient is
bounded independently of $\epsilon$, because the potentials are $O(\epsilon)$ there by the zero scalar
trace and bounded gradients. Its squared distance to $q$ integrates to $o(\epsilon)$ by \e{x35} including
the derivative-of-cutoff term. Hence the well energy also tends to zero on the whole inner strip. No
second derivative of the rough distance cutoff is being assumed.

\topic{Matching the interior kernels} Fix a small $r_1<r_0/8$ with $|D(Dz)|(\{d=r_1\})=0$, possible by
local BV. On $\{d\ge r_1\}$ choose the finite kernels and smooth weights of \sref{kernels} to within a
prescribed wall-cost error, on a compact interior neighborhood. On the boundary side use the fixed
$\rho$. Make a smooth transition between the kernel mixtures in a band $|d-r_1|<b$ with $b<r_1/4$. Such
cutoffs exist by positive separation of the two closed sides. Choose the band after fixing the finite
list. Its limiting cost by \e{x10} is bounded by a list-dependent constant times gradient variation on
the closed band, which tends to zero as $b\downarrow0$. Weight derivatives may depend on $b$, since the
diffuse limit is taken for fixed weights. The default convolution below the band and above the lifted
strip costs $O(r_1^{1/2})$ by \e{x34}, allowing a final overlapping dyadic strip. The entire operation
is defined by interior convolutions where their supports fit, and by the lift near the boundary. For
fixed choices the functions converge strongly in $W^{1,1}$ by local convolution convergence and
boundedness on the shrinking strip. Send the interior tolerance and $r_1$ to zero diagonally. This proves
\e{x33}.

Finally apply \e{x33} to each $z_j$ of \e{sharpclip}. For each $j$ choose
a threshold below which the error in $X$ and the excess over $J(z_j;\Omega)$
are at most $1/j$. Make the thresholds strictly decreasing to zero and use
the corresponding recoveries between successive thresholds. This yields
the clamped $\Gamma$-upper bound for the full family. Together with
\e{clower} and \e{x1} it proves the theorem.
\end{proof}

\section{Quantitative compactness}\label{compact}

We turn to Theorem~\ref{selectionthm}. The local determinant argument used in
\sref{strip} has a global version for gradients before taking the limit.

Put $P=\HH(\partial\Omega)$ and extend gradients by zero to the whole plane.
For $E=A_\epsilon(v)<\infty$ there is a numerical constant $C_*$ such that
\begin{equation}\label{eq:x17}
 \|\widetilde {Dv}(\cdot+h)-\widetilde {Dv}\|_{L^4(\mathbb R^2)}^4
 \le C_*\left\{|h|(E+P)+\epsilon E\right\}.
\end{equation}

\topic{A determinant estimate off the circle}
Multiply the two polynomials in \e{3} by a fixed smooth radial cutoff
equal to one on $B_2$ and zero outside $B_3$, obtaining $F_0,F_1$.
For $p,q\in\R^2$ write $\Delta F_j=F_j(p)-F_j(q)$ and $W(p)=(1-|p|^2)^2$.
We claim
\[
 \det(\Delta F_0,\Delta F_1)
      \ge \tfrac19 |p-q|^4-C\big(W(p)+W(q)\big).
\]
If either norm exceeds two, the wells control the fourth power of the
larger norm and the truncated determinant is bounded. Otherwise choose
coordinates in which $p=(x+a,y)$ and $q=(x-a,y)$, $a\ge0$.
The double-angle transformation of the polynomial pair holds on the
whole plane by expansion, so this rotation preserves the determinant.
Writing $D=1-x^2-y^2-a^2$, direct subtraction gives
\[
 \begin{aligned}
 \det(\Delta F_0,\Delta F_1)
    &=16a^2(D+2a^2/3)(1-2x^2-2a^2/3),\\
 W(p)+W(q)&=2D^2+8a^2x^2 .
 \end{aligned}
\]
Since $a^2\le1+|D|$ and $a\le2$, the first line is at least
$32a^4/9-Ca^2|D|-Ca^2x^2$. Absorb the middle error by Young's inequality
to get the claim. In particular projection onto the circle is unnecessary.

Apply \e{x18} to $F_j(Dv)$ extended by zero. The fields are bounded and the
variations of their divergences are $O(E+P)$ by the skew derivative on
the circle, Young's inequality and the boundary trace. On the overlap
of the two translated domains use the determinant bound and
$\int W(Dv)\le\epsilon E$. The set where only one gradient is in the domain
has area at most $P|h|$ by the BV translation inequality. There the determinant
is bounded and the fourth power is controlled by $2+2W(Dv)$ at the
interior point. This proves \e{x17}.

As $\epsilon_i\to0$, bounded energy implies precompactness of the gradients in $L^4$ by the translation
criterion, since finitely many initial terms have their own translation continuity. Subtract means
componentwise for free boundary, or use the zero trace in the Dirichlet case. Poincar\'e then yields
strong $W^{1,4}$ compactness along subsequences. An explicit approximation bound follows for $\Pi_h$,
averaging zero-extended gradients on squares of side $h$. Jensen's inequality on each square and
integration over translations in $[-h,h]^2$ give
\begin{equation}\label{eq:x19}
 \|\widetilde {Dv}-\Pi_h\widetilde {Dv}\|_4^4
 \le 4 C_* \big(\sqrt2 h(E+P)+\epsilon E\big).
\end{equation}

The same bounds with $\epsilon=0$ hold at finite limit energy, by recovery
and lower semicontinuity of the fourth-power integral under $L^1$ convergence.

\topic{Compactness at the critical exponent}
The planar $L^6$ bound for gradients is due to \cite[Theorem~6.1]{ADLM}.
We localize the argument to identify when the endpoint is compact.
Suppose $\epsilon_i\to0$, $p_i=Dv_i\to p$ in $L^4$ and the bounded energy
measures $e_i\,dx$ converge to $m$ on $\bu$. Set $T_i=(|p_i|-2)_+^3$.
Then $\|T_i\|_1\le C\epsilon_i A_{\epsilon_i}(v_i)$ and
$|DT_i|\le C e_i$ a.e. by the chain rule and Young's inequality.
The embedding $W^{1,1}(\Omega)\hookrightarrow L^2(\Omega)$ bounds
$\|T_i\|_2$, hence $\|p_i\|_6$. Interpolation gives strong convergence for
every exponent below six.

For any weak limit $\gamma$ of $T_i^2\,dx$ on $\bu$, the same embedding
applied to $\phi T_i$ for fixed smooth $\phi\ge0$ gives
\[
 \left(\int \phi^2\,d\gamma\right)^{1/2}\le C_\Omega\int\phi\,dm .
\]
The terms involving $T_i$ without derivatives tend to zero in $L^1$.
By regularity $\gamma(A)\le C_\Omega m(A)^2$ on every Borel set $A$.
Thus $\gamma$ is carried by the atoms of $m$, as is seen by partitioning
the nonatomic part of $m$ into sets of arbitrarily small mass.
If $m$ has no atoms, $T_i\to0$ in $L^2$ and $p_i\to p$ in $L^6$ by
truncating at length two. Poincar\'e gives the corresponding assertions
for the normalized potentials.

The distinction is necessary. At an interior point $x_0$ perturb
$a\cdot x$, $|a|=1$, by $\epsilon f((x-x_0)/\epsilon^{3/2})$ with
nonzero $f\in C_c^\infty(B_1)$. The gradient perturbation has sixth power
integral $\int|Df|^6$, while the energy tends to
$\int(|D^2f|^2+|Df|^4)$ by scaling. The perturbation vanishes in $W^{1,4}$,
so strong $W^{1,6}$ compactness fails, even after subtracting means.
For any fixed $s>6$ replace the prefactor $\epsilon$ by
$\epsilon^{3/2-3/s}$. The $s$th power of the gradient error then
integrates to $\int|Df|^s$, while the bending and well costs are
$O(\epsilon^{1-6/s})$ and $O(\epsilon^{2-12/s})$, respectively.
Thus even almost minimizers need not be compact above the endpoint.

\topic{Stronger topologies}
The same $\Gamma$-limits hold in strong $W^{1,s}(\Omega)$ for every finite
$s\ge1$, in particular for the exponent $3$ in \cite{ADLM}. The lower bound
follows by inclusion. The recoveries at finite values can be chosen with a
uniform gradient bound. In \sref{kernels} each $P_\epsilon$ is an average of unit
vectors. For each fixed kernel list and partition, decrease the threshold for
$\epsilon$ until the error in $Dv_\epsilon-P_\epsilon$ is at most one in supremum
norm. This also applies to the transition between kernel mixtures in \sref{recover}.
At the physical boundary the bound depends only on the fixed lift and cutoff,
independently of the width of the collar on which the clipped potential equals $d$.
These bounds persist under the diagonal choices. Interpolation and the Poincar\'e
inequality with component means give the assertion.

\section{Zero states and a disk estimate}\label{zero}

At fixed $\epsilon>0$ the free zero states are exactly unit affine functions on each connected component.
More quantitatively, for a connected domain,
\[
 \inf_{|e|=1}\|Dv-e\|_{L^2}
       \le 2 C_{\rm P}\sqrt{E/\epsilon}
                    +\sqrt{\epsilon E}.
\]
Here $C_{\rm P}$ is the $L^2$ Poincar\'e constant. Subtract the gradient mean, apply Poincar\'e, then
project that mean onto the circle using the triangle inequality and the well defect.

At the free $\Gamma$-limit the zero set consists exactly of eikonal potentials with all smooth entropy
productions zero. Necessity follows from \sref{finish}. Conversely the zero measure controls all the
productions, so \e{13} and \e{x4} give zero cost. Equivalently, the field has unit length a.e. and on each interior ball it is either
a single signed radial field about a point in that ball or has a continuous representative with complete
straight gradient chords in the ball. The forward implication is the classification in \sref{rigidity}.
Conversely the continuous case is locally Lipschitz by the line intersection estimate there. In the
radial case the $1/r$ gradient derivative is integrable and no point divergence occurs, by a circle
cutoff. Both cases give zero entropy productions by the chain rule. On a convex domain one may apply the
classification on the entire domain. The free minimizing set thus includes nonaffine functions even
though every exact positive-parameter zero state is affine.

For a connected domain satisfying \e{x1} a zero state of $\mathcal D$ exists precisely for a disk and is
its inward distance. Here is a proof without convexity of the domain. The continuous potential vanishes
on the boundary, is nonconstant, and has a nonzero interior extremum. A continuous unit gradient is
impossible at that extremum. The local classification gives a signed radial field near it, with center
the extremum $z$. On each ray every closed segment from $z$ ending strictly before first exit
lies in a thin open convex tube compactly contained in $\Omega$. In the tube the radial alternative is
forced by the cluster directions at $z$. Thus $u(z+r e)=u(z)\pm r$ with the same sign on every ray up to
first exit. The first exit radius is $|u(z)|$ in every direction, so the full sphere is boundary and
connectedness gives exactly the disk. The wrong sign has positive boundary cost. On a disk the inward
distance is a unit field potential with one radial singularity and zero cost.

\topic{A quantitative disk estimate}
In $B_R(0)$ put $r=|x|$, $n=x/r$ and $p_*=-n$. With the center and sign fixed in
this way, every $u$ of finite clamped energy satisfies
\begin{equation}\label{eq:x20}
             \int_{B_R}|Du-p_*|^4\,dx\le 3R\,\mathcal D(u).
\end{equation}
The constant is sharp. For $u=-d$ both sides are $16\pi R^2$.

The polynomial pair in \e{3} detects the angular error when tested against
twice the polar angle. Write $n=(\cos\theta,\sin\theta)$, and take
$\psi=rL(r)(\cos2\theta,\sin2\theta)$ with $\psi(0)=0$. We use $L=1$ and
$L=\log_+(r/s)=\max(0,\log(r/s))$ for $0<s<R$. Both tests are Lipschitz.
If $|z|=1$ and $w=z\cdot n$, the double-angle rule gives
\[
 \sum_{j=0}^1 D\psi_j\cdot\big(\Phi_{n_j}(z)-\Phi_{n_j}(p_*)\big)
 =\tfrac43\big[L(1+w)^2(2-w)+rL'(1+w^3)\big].
\]
Indeed in the radial frame the two derivatives have factors $L+rL'$ and $2L$,
and the corresponding components of the fluxes at $z$ are $4w^3/3$ and
$2w-4w^3/3$. Subtract their values at $w=-1$.

Take $z=Du$ at finite energy. By \e{gauss} the absolute integral of the left
side is at most $\|\psi\|_\infty\mathcal D(u)$. The reference field has zero
production and trace $-\nu$, so the boundary difference has exactly the
variation in Theorem~\ref{dirichlet}. With $L=1$ the integrand is
$(2-w)|Du-p_*|^4/3$, which proves \e{x20}. Equality requires
$\int_{B_R}(R-r)\,d\lambda=0$ since $|\psi|=r$. Hence $\lambda=0$, and the
interior classification with zero scalar trace just proved leaves only $d$
and $-d$. Both give equality. With the logarithmic weight,
$1+w^3\ge 3(1+w)/4$ yields
\[
         \int_{B_R}|Du-p_*|^2\,dx
             \le 4\pi s^2+2R\log(R/s)\mathcal D(u).
\]

For $p=Dv$, $E=A_\epsilon^D(v)<\infty$, write
$\beta=(E+\sqrt{\epsilon E})/R$. The boundary contributions of $p$ and $p_*$
cancel exactly. By \e{7} the total variation of the production pair at $p$
is bounded by $\sqrt2 E$. Projecting $p$ to a unit vector $\hat p$ in the flux
integral, with any choice at zero, incurs an error at most
\[
 C\|D\psi\|_\infty\int_{B_R}(1+|p|^2)\big|1-|p|^2\big|
 \le C\|D\psi\|_\infty(R\sqrt{\epsilon E}+\epsilon E).
\]
Also $\int|p-\hat p|^2\le\epsilon E$. For $0<\beta<1/2$ choose
$s=R\sqrt\beta$. Since $\epsilon E/R^2\le\beta^2$ and
$\|D\psi\|_\infty\le C(1+\log(R/s))$, the same logarithmic test gives
\[
 R^{-2}\int_{B_R}|Dv-p_*|^2\,dx\le C\beta(1+|\log\beta|).
\]
In particular the left side is bounded by
$C(\beta^{1/3}+\epsilon E/R^2)$ for all $\beta$, using the unit chord
bound when $\beta\ge1/2$.

For $0<\epsilon<R$, the trial potential $R-r$ outside $r=\epsilon$, continued by
$R-\epsilon/2-r^2/(2\epsilon)$ inside, is $C^1$ across the join. Direct integration gives
\[
       \min A_\epsilon^D
       \le 2\pi\epsilon\log(R/\epsilon)+7\pi\epsilon/3.
\]
For minimizers this gives $\beta=O((\epsilon/R)\log(R/\epsilon))$ as
$\epsilon/R\downarrow0$. The logarithmic test therefore bounds the mean squared
gradient error by $O((\epsilon/R)\log^2(R/\epsilon))$. For a near-minimizer add
its excess to the trial bound before estimating $\beta$.

\section{Minimizing sequences and separation}\label{minima}

For free data or clamped data satisfying \e{x1} let $\mathcal E$ denote the corresponding limit,
$a=\min\mathcal E$, and $\mathcal M$ its set of minimizing gradients extended by zero. Fix component
means in the free case. The limit sublevels are compact in $W^{1,4}$ by \e{x17} and lower semicontinuity.
There is a finite competitor, affine in the free case and $d$ in the clamped case by \sref{contact}. The
direct method gives positive-parameter minimizers as well, using the Hessian bound at fixed $\epsilon$,
compact gradient embedding into $L^4$, and closed traces. The two $\Gamma$ inequalities and compactness
imply convergence of the minima and that every sequence with vanishing excess has subsequences converging
strongly in $W^{1,4}$ to minimizers. Every limit minimizer occurs as the limit of such a sequence by
recovery. In particular for a connected nondisk satisfying \e{x1} the Dirichlet minimum is strictly
positive.

More generally, for any sequence of admissible diffuse competitors converging in $X$
to a finite-energy $u$, convergence of the energies to $\mathcal E(u)$ is
equivalent to weak convergence of the full
diffuse energy measures on the closure to
\[
 \lambda\qquad\text{or}\qquad
 \lambda+\tfrac83\HH\rest W_{\partial}
\]
in the free or clamped case respectively. Indeed energy convergence bounds
the masses. The proof of the lower bound gives domination of the indicated
measure by every subsequential limit, using \e{clower} in the second case. Equality of masses then
forces equality of measures. The converse follows by testing with one.
Both limiting measures are atomless. By \sref{compact} the convergence
is then strong in $W^{1,6}$, since every subsequence has a further
subsequence with this property. For a minimizing limit the energy
condition is precisely vanishing excess by convergence of the minima.
This proves the endpoint assertion for almost minimizers.

\topic{Local equipartition}
Denote the limiting measure just displayed by $\ell_u$. Let $a_i,b_i$
be the measures with densities $\epsilon_i|D^2v_i|^2$ and
$\epsilon_i^{-1}(1-|Dv_i|^2)^2$, respectively. For any bounded-energy
sequence converging to $u$ in $X$, pass to a subsequence on which
$a_i\rightharpoonup^* a_0$ and $b_i\rightharpoonup^* b_0$ on $\bu$.
For each $t>0$ the same competitors at scale $t\epsilon_i$ satisfy
the same trace conditions. The localized lower bound gives
\[
              \ell_u\le t a_0+t^{-1}b_0 .
\]
Consequently, for every Borel $B\subset\bu$,
\[
 \ell_u(B)^2+\big(a_0(B)-b_0(B)\big)^2
                      \le \big(a_0(B)+b_0(B)\big)^2 .
\]
Indeed the infimum on $B$ is $2\sqrt{a_0(B)b_0(B)}$, also when
one mass vanishes. At energy convergence $a_0+b_0=\ell_u$,
so both measures equal $\ell_u/2$. Uniqueness removes the
subsequence. In particular the two terms divide the cost of a reversed
boundary trace equally.

\topic{A description by continuous tests}
Consider eikonal potentials with component means fixed in the free case
and zero scalar trace in the clamped case. In the free case use all pairings
of $\mu_u$ in \e{3} with smooth compactly supported vector tests in $\Omega$
of pointwise Euclidean norm at most one. In the clamped case replace these by
\[
 -\sum_{j=0,1}\int_\Omega \Phi_{n_j}(Du)\cdot D\psi_j\,dx
   +\sum_{j=0,1}\int_{\partial\Omega}\psi_j\,\Phi_{n_j}(-\nu)\cdot\nu\,ds ,
\]
where $\psi=(\psi_0,\psi_1)$ is smooth and compactly supported in a ball
containing $\bu$, with $|\psi|\le1$. On the finite class, \e{gauss}
identifies the measure tested here as the interior pair plus the boundary
flux difference. The latter has variation $\tfrac83\HH\rest W_{\partial}$ by \e{12}.

Include the zero test. The observables are continuous under strong $X$ convergence
on the eikonal class, and their supremum equals $\mathcal E$. Indeed for finite
energy this is the formula for variation just established. If the supremum is
finite, testing inside $\Omega$ gives $M_u(\Omega)<\infty$.
This is exactly the hypothesis of Lemma~\ref{pair} for a unit gradient.
Theorems~\ref{main}
and~\ref{dirichlet} then give finite energy under the stated hypotheses.
Thus the polynomial tests alone suffice, also for infinite values.

\topic{Separation on a fixed domain} Take a countable dense list of the tests in the smooth topology on a
compact exhaustion and let $E_n$ be the maximum of the first $n$ observables including zero. Such a list
suffices by separability and continuity of each pairing in the test data. Choose any finite $K>a$, for
instance one more than the above competitor cost. Let $\mathcal K$ consist of normalized unit-gradient
potentials with the scalar trace if required and satisfying the limit bound \e{x17} with $E=K$ for all
translations. This is compact by the translation criterion and closedness. Then
\begin{equation}\label{eq:x21}
 a=\lim_n\min_{\mathcal K}E_n,\qquad
 \mathcal M=\{\widetilde{Du}:u\in\mathcal K,\ E_n(u)\le a
                                      \text{ for every }n\}.
\end{equation}
The monotone minima converge by extraction of minimizers on the compact set and testing first at every
fixed smaller index. For a disconnected domain all mean normalizations and trace restrictions here are
imposed componentwise.

In particular, put $r_h=(4\sqrt2 C_*h(K+P))^{1/4}$. For each $h,t>0$ restrict $\mathcal K$ to the closed condition
$\operatorname{dist}_4(\Pi_h\widetilde{Du},\Pi_h\mathcal M)\ge t$.
On this restriction the increasing minima of the $E_n$ eventually exceed $a$, by \e{x21} and compactness,
with empty minimum interpreted as infinity. For any such index put $b=\min(K,\min_{\rm
restriction}E_n)>a$. Then
\begin{equation}\label{eq:x22}
 \mathcal E(u)< b
       \quad\Longrightarrow\quad
       \operatorname{dist}_4(\widetilde{Du},\mathcal M)
                                      \le t+2r_h .
\end{equation}
Indeed $\mathcal E(u)<b$ puts the normalized $u$ in $\mathcal K$ by \e{x17}
and excludes the indicated closed restriction since $E_n(u)\le\mathcal E(u)$.
Apply \e{x19} to $Du$ and to a minimizing gradient whose cell averages are within
$t$ of those of $Du$. The threshold is variational and domain dependent. This completes the proof of
Theorem~\ref{selectionthm}.\qed

\section*{Scope of the companion checks}
The proofs are analytic. The companion program checks identities for the fluxes,
determinants, profiles, signed turns and height costs. It tests finite component counts
on triangulated disks, including paired functions raised independently on four
disjoint open vertex stars. The polygonal turning formula is tested numerically
on 504 affine examples with tolerance $10^{-11}$. Further checks concern
the off-circle determinant expansion in \sref{compact},
the tangent-ball comparison in \sref{fractional},
the angular matching in Lemma~\ref{pair}, the entropy contraction in \e{x15},
strip factors in \e{x29}, the oriented tails in the proof of \e{x10} and the
radial test in \sref{zero}. These tests do not certify the continuum compactness,
covering, trace, gluing or recovery arguments.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}